\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[final,tracking=smallcaps,protrusion=true,expansion=true]{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{longtable}
\usepackage{needspace}
\makeatletter
\def\subsection{\@startsection{subsection}{2}\z@{.5\linespacing\@plus.7\linespacing}{-.5em}{\normalfont\bfseries\boldmath}}
\def\@captionheadfont{\scshape\microtypesetup{tracking=false}}
\def\LT@makecaption#1#2#3{\LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\columnwidth{\@makecaption{#2}{#3}}\hss}}}
\makeatother
\usepackage[shortlabels]{enumitem}
\setlist{itemsep=2pt,topsep=4pt,parsep=0pt,partopsep=0pt}
\usepackage{xcolor}
\usepackage[letterpaper,textwidth=6in,textheight=8.6in,heightrounded,marginratio=1:1,vmarginratio=1:1]{geometry}
\definecolor{linkblue}{RGB}{28,72,140}
\usepackage[unicode,colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}
\mathchardef\UrlBigBreakPenalty=10000
\usepackage[capitalize,noabbrev,nosort]{cleveref}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Qp}[1]{\mathbb{Q}_{#1}}
\newcommand{\Zp}[1]{\mathbb{Z}_{#1}}
\newcommand{\Fq}[1]{\mathbb{F}_{#1}}
\newcommand{\PP}{\mathbb{P}}

\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\Nm}{N}
\DeclareMathOperator{\disc}{disc}

\DeclareMathOperator{\type}{type}
\newcommand{\Norm}[2]{\Nm_{#1}\!\left(#2\right)}
\newcommand{\isom}{\simeq}

\newcommand{\Aeta}{A_{\eta}}
\newcommand{\feta}{f_{\eta}}
\newcommand{\Lo}{L_{8}}
\newcommand{\Lt}{L_{24}}
\newcommand{\vt}{\theta}

\newcommand{\Sel}{\Lt(S,5)}
\newcommand{\OS}{\mathcal{O}_{S}}
\newcommand{\PT}{\mathfrak{P}}
\newcommand{\pe}{\mathfrak{p}}
\newcommand{\qQ}{\mathfrak{Q}}
\newcommand{\qq}{\mathfrak{q}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\Iq}{I(q)}
\newcommand{\Mq}{M_{q}}
\newcommand{\NM}{\mathsf{N}}
\newcommand{\TT}{\mathsf{T}}
\newcommand{\sym}{\chi}
\newcommand{\Lop}[1]{L_{8,#1}}
\newcommand{\Ltp}[1]{L_{24,#1}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}

\begin{document}

\title[The generalized Fermat equation $x^2+y^5=z^7$]{The generalized Fermat equation $\boldsymbol{x^2+y^5=z^7}$}
\author{Manvir Jaswal}
\address{Toronto, Canada}
\email{manvirjaswal@icloud.com}
\hypersetup{pdftitle={The generalized Fermat equation x\unichar{"00B2}+y\unichar{"2075}=z\unichar{"2077}},pdfauthor={Manvir Jaswal}}

\begin{abstract}
We show that the equation $x^2+y^5=z^7$ has no solution in nonzero coprime integers, assuming a classification theorem from Putz's thesis, which has not appeared in a refereed journal.  Equivalently, none of the equations $x^2+y^5=z^7$, $x^2+y^7=z^5$, $x^5+y^7=z^2$ has a solution in nonzero coprime integers.  Putz attaches to a solution an octic algebra, the fibre of a Belyi map of degree $8$, and proves that it is always isomorphic to one fixed octic field $L_8$.  We prove unconditionally that no solution has fibre isomorphic to $L_8$, by a fifth-power descent over a field $L_{24}$ of degree $24$ that Putz introduced, completed by fifth-power residue symbols at five auxiliary primes.  We also prove, without assuming the generalized Riemann hypothesis, that $L_{24}$ has class number $1$, using a criterion of Belabas, Diaz y Diaz and Friedman.
\end{abstract}

\maketitle
\setcounter{tocdepth}{1}
{\hypersetup{linkcolor=black}\tableofcontents}

\section{Introduction}\label{sec:intro}

\subsection{The equation}\label{sec:intro-equation}

For integers $p,q,r\ge2$ the \emph{generalized Fermat equation} of signature $(p,q,r)$ is
\[
x^p+y^q=z^r,\qquad \gcd(x,y,z)=1,\qquad xyz\ne0 .
\]
When $1/p+1/q+1/r<1$, Darmon and Granville~\cite{DarmonGranville} proved that it has only finitely many solutions, and the Fermat--Catalan conjecture predicts that, taken over all such signatures together, there are only finitely many solutions in positive integers (counting $1+2^3=3^2$ once).  Ten are known, and in each of them one exponent is $2$ (see~\cite{BMS} and the survey~\cite{Survey}).  This paper concerns the signature $(2,5,7)$.  Ratcliffe and Grechuk~\cite[\S1.1]{Survey} note that, among the signatures $(p,q,r)$ with $p$, $q$, $r$ prime and $1/p+1/q+1/r<1$, it is the one with the smallest sum $p+q+r$ for which the equation was open.

Signatures whose exponents are three distinct primes form one of the main families of open cases.  As Putz notes~\cite[p.~2]{Putz}, the only such signatures resolved when he wrote his thesis were $(2,3,7)$~\cite{PSS07} and, assuming the generalized Riemann hypothesis, $(2,3,11)$~\cite{FNS20}.  For $(3,5,7)$, Dahmen and Siksek~\cite{DahmenSiksek} resolve the equation under divisibility conditions, and the recent preprints of Chocian~\cite{Chocian26} and of the author~\cite{Jaswal357} treat the whole equation.  Both build on a classification due to Dahmen, Siksek and Putz, which the second states as a hypothesis.  The modular method needs a Frey curve, and Frey elliptic curves are available for the signatures $(2,3,p)$ over $\Q$ and $(q,q,r)$ over number fields~\cite[p.~3]{Putz}.  For other signatures Darmon's programme~\cite{Darmon00} would use Frey abelian varieties instead, but it depends on modularity results, and on large-image results for the associated Galois representations, that are not yet available~\cite[p.~2]{Putz}.  Putz instead works with a Belyi map, as we recall in \cref{sec:intro-putz}.

We prove that $x^2+y^5=z^7$ has no solution in nonzero coprime integers, assuming Putz's reduction of the problem to a single number field (\cref{thm:putz} below).  Because two of the three exponents are odd, a solution of any one of
\[
x^2+y^5=z^7,\qquad x^2+y^7=z^5,\qquad x^5+y^7=z^2
\]
gives a solution of the others after changing signs and moving a term across the equation (for instance, $x^2+y^7=z^5$ is $x^2+(-z)^5=(-y)^7$).  Following Putz~\cite{Putz}, we write the equation as
\begin{equation}\label{eq:main}
X^5+Y^2=Z^7,\qquad \gcd(X,Y,Z)=1,\qquad XYZ\ne0,
\end{equation}
so that $(X,Y,Z)=(y,x,z)$ for a solution of $x^2+y^5=z^7$.  A prime dividing two of $X,Y,Z$ divides the third, so $X,Y,Z$ are pairwise coprime.  We call a triple of integers satisfying~\eqref{eq:main} a \emph{solution}.  Signs are allowed.

\subsection{Putz's reduction}\label{sec:intro-putz}

Put
\begin{equation}\label{eq:psi}
\psi(t)=25t^3+20t^2+14t+14,\qquad \Psi(t)=10t^4+4t^3+2t^2+2t-1 .
\end{equation}
The rational function $\varphi(t)=4t^5\psi(t)/(4t-1)$ of degree $8$ satisfies $\varphi(t)-1=\Psi(t)^2/(4t-1)$, because
\begin{equation}\label{eq:belyi}
4t^5\psi(t)-(4t-1)=\Psi(t)^2 .
\end{equation}
So, as a map $\PP^1\to\PP^1$, $\varphi$ is ramified only above $0$, $1$ and $\infty$, with ramification indices $(5,1,1,1)$ above $0$, $(2,2,2,2)$ above $1$ and $(7,1)$ above $\infty$: it is a Belyi map adapted to the exponents $5$, $2$, $7$.  For a solution put
\begin{equation}\label{eq:eta}
\eta=\frac{X^5}{Z^7}\in\Q\smallsetminus\{0,1\},\qquad 1-\eta=\frac{Y^2}{Z^7},
\end{equation}
and let $\Aeta$ be the fibre of $\varphi$ above $\eta$, that is, the $\Q$-algebra
\begin{equation}\label{eq:Aeta}
\Aeta=\Q[t]/(\feta),\quad \feta(t)=4t^5\psi(t)-\eta(4t-1)=100t^8+80t^7+56t^6+56t^5-4\eta t+\eta .
\end{equation}
It has dimension $8$ and is \'etale (\cref{lem:disc}), and it is unramified at every prime other than $2$, $5$ and $7$~\cite[Proposition~4.11]{Putz}.  Following the method of Darmon and Granville, Putz~\cite[Chapter~4]{Putz} determines the possible completions of $\Aeta$ at $2$, $5$ and $7$, and at $3$, where $\Aeta$ is unramified but its possible completions still restrict the fields that can occur~\cite[Theorem~4.6]{Putz}.  He then excludes the cases in which $\Aeta$ is not a field or has a subfield of degree $2$ or $4$ (using, among other tools, Chabauty's method on elliptic curves), and enumerates the octic fields with the required local behaviour by targeted Hunter searches: enumerations of the polynomials whose coefficients satisfy the bounds that follow from Hunter's theorem and the congruences modulo powers of $2$, $3$, $5$ and $7$ that the required completions impose.  The polynomials within Hunter's bounds include a defining polynomial of every primitive number field of a given degree and discriminant.  The largest of these searches took about $46\,000$ hours of processor time~\cite[\S3.7.1]{Putz}.  The outcome is his Theorem~4.33 (\cref{thm:putz} below): for every solution, $\Aeta$ is isomorphic to the field
\begin{equation}\label{eq:L8}
\begin{gathered}
\Lo=\Q(a),\qquad h(a)=0,\\
h(x)=x^8+4x^7-28x^6-168x^5-140x^4+560x^3+840x^2-480x-940 .
\end{gathered}
\end{equation}
From this Putz derives congruence conditions on solutions, for example $5\mid X$ and the absence of solutions with $2\mid X$ or $4\mid Z$~\cite[Theorem~4.34 and Corollary~4.35]{Putz}.  He discusses three strategies for excluding $\Lo$ and leaves each open~\cite[\S4.5]{Putz}.  In a lecture in April 2025, Dahmen described partial resolutions for the signatures $(2,5,7)$ and $(3,5,7)$ under stringent congruence conditions, from work in part joint with Siksek and Putz~\cite{DahmenTalk}.

\subsection{Main results}

\Cref{thm:L8} below is our main unconditional result.  \Cref{thm:main}, which resolves the equation, combines it with Putz's theorem and is conditional on that theorem.

Let $b$ be a root of $\psi$ in an algebraic closure of $\Lo$.  The polynomial $\psi$ is irreducible over $\Lo$ (\cref{lem:fields}), so $\Lt=\Lo(b)$ is a field of degree $24$.

\begin{theorem}\label{thm:L8}
Let $(X,Y,Z)$ be a solution of~\eqref{eq:main}.  Then $\Aeta$ is not isomorphic to $\Lo$.
\end{theorem}

The proof uses the fact that the class number of $\Lt$ is $1$ (\cref{thm:classnumber}), which we prove in \cref{app:classnumber} without assuming the generalized Riemann hypothesis.  Together with Putz's theorem, \cref{thm:L8} gives:

\begin{theorem}\label{thm:main}
Assume that for every solution of~\eqref{eq:main} the algebra $\Aeta$ is isomorphic to $\Lo$, as Putz's Theorem~4.33~\cite{Putz} asserts \textup{(}\cref{thm:putz}\textup{)}.  Then the equation $x^2+y^5=z^7$ has no solution in nonzero coprime integers $x,y,z$.  Equivalently, none of the equations $x^2+y^5=z^7$, $x^2+y^7=z^5$ and $x^5+y^7=z^2$ has a solution in nonzero coprime integers.
\end{theorem}

\begin{proof}
By hypothesis, a solution of~\eqref{eq:main} has $\Aeta\isom\Lo$, which \cref{thm:L8} excludes.  The equivalent forms follow from \cref{sec:intro-equation}.
\end{proof}

\subsection{The idea of the proof}\label{sec:idea}

Suppose that $\Aeta\isom\Lo$, and let $\vt\in\Lo$ be the image of the class of $t$, so that $\feta(\vt)=0$, that is,
\begin{equation}\label{eq:theta}
4\vt^5\psi(\vt)=\eta\,(4\vt-1).
\end{equation}
Since $\eta=X^5/Z^7$, \eqref{eq:theta} says that $\vt^5\psi(\vt)=X^5(4\vt-1)/(4Z^7)$.  Over $\Lt$ the factor $\vt-b$ of $\psi(\vt)$ becomes available, and the descent studies it modulo fifth powers, through the element
\begin{equation}\label{eq:E}
E=80000\,(\vt-b)\,\psi(\vt)^3\in\Lt .
\end{equation}
The constant $80000=2^7\cdot5^4$ only normalizes $E$.  Its factor $5^4$ cancels, up to fifth powers, the denominator $25$ of $\Norm{\Lt/\Lo}{\vt-b}=\psi(\vt)/25$ (see~\eqref{eq:normpsi}), since $80000^3/25=2^{21}\cdot5^{10}$ (\cref{prop:D2}).  Its factor $2^7$ is a choice of normalization, with which the norm of $E$ is $2$ times a fifth power.  Any other power of $2$, or any other nonzero rational constant, would serve equally well: it would change the class of $E$ by a fixed class, and the conditions below accordingly.

The proof has four steps.
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item \emph{Descent} (\cref{sec:descent}).  Because $X$ and $Z$ are coprime, the valuation of $E$ at every prime of $\Lt$ not above $2$, $5$ or $7$ is divisible by $5$ (\cref{prop:D1}).  So the class of $E$ lies in the finite group $\Sel$ of classes in $\Lt^\times/\Lt^{\times5}$ with this property, where $S$ is the set of primes of $\Lt$ above $2$, $5$ and $7$.  Moreover, for every $\vt\in\Lo$ the norm of $E$ to $\Lo$ is $2$ times a fifth power (\cref{prop:D2}).  This is the reason for the factor $\psi(\vt)^3$: up to a constant it is the cube of the norm of $\vt-b$, and for any element $u$ of a cubic extension, $u\cdot\Nm(u)^3$ has norm $\Nm(u)^{10}$, a fifth power.
\item \emph{Local conditions at $2$ and $5$} (\cref{sec:local}).  The field $\Lt$ has a single prime above $2$, and it is totally ramified (\cref{lem:labels}).  There the valuation of $E$ is $3$ modulo $5$ for every $\vt\in\Lo$, a consequence of the norm identity (\cref{lem:two}).  At the seven primes above $5$ the valuations of $E$ modulo $5$ are $2,3,0,0,0,0,0$ for every solution (\cref{prop:five}).  Because $\vt$ generates $\Lo$, the factorization of $\feta$ over $\Qp5$ must match the decomposition of $5$ in $\Lo$, and Newton polygons then determine the valuations.  The proof also shows $5\nmid YZ$.
\item \emph{Auxiliary primes} (\cref{sec:aux}).  If a prime $q\notin\{2,5,7\}$ divides $XYZ$, then $\eta$ reduces modulo $q$ to one of the branch points $0$, $\infty$, $1$ of $\varphi$, and the splitting of $\Aeta$ at $q$ is then of one of three restricted kinds, read off from the factorizations modulo $q$ of $\psi$, of binomials $s^5-c$ and $s^7-c$, and of $\Psi$ (\cref{prop:A1}).  A search of the primes $q\equiv1\pmod5$ up to $700$, for which $\Fq q$ contains the fifth roots of unity, finds sixteen at which the splitting of $\Lo$ is of none of these kinds, so that $q\nmid XYZ$.  Then the residues of $\vt$ at the primes of $\Lo$ above $q$ are roots of the reduction of $\feta$ modulo $q$, which depends only on $\eta\bmod q$.  Running through all values of $\eta\bmod q$ and all such roots gives a finite set $\Iq$ that must contain the vector of fifth-power residue symbols of $E$ at the primes of $\Lt$ above $q$ (\cref{prop:A2}).
\item \emph{The sieve} (\cref{sec:selmer,sec:sieve}).  Since the class number of $\Lt$ is $1$ (\cref{thm:classnumber}), $\Sel$ is the group of $S$-units of $\Lt$ modulo fifth powers.  It has dimension $24=r_1+r_2-1+\#S$ over $\F_5$, where $(r_1,r_2)=(2,11)$ is the signature of $\Lt$ and $\#S=12$, and \cref{tab:B} gives a basis of it consisting of $S$-units.  The norm condition cuts the possible classes of $E$ to an affine subspace of dimension $14$, and the valuations at the primes above $5$ cut it to dimension $10$.  The sieve then uses the conditions at the five auxiliary primes with the smallest proportion $\#\Iq/5^m$, where $m$ is the number of primes of $\Lt$ above $q$.  Taken in turn, $q=181,311,131,251,101$ leave $36\,875$, $567$, $19$, $1$ and $0$ classes (\cref{thm:sieve}).
\end{enumerate}
The last step is a finite computation over $\F_5$, and all of its data are printed in \cref{app:data}.

That five primes are enough is not surprising.  At an auxiliary prime $q$ the norm condition ties together the symbols of $E$ above each prime of $\Lo$, so on the affine subspace of dimension $10$ the vector of symbols at $q$ takes at most $5^{m-m'}$ values, where $m'$ is the number of primes of $\Lo$ above $q$.  At the five primes used it takes exactly $5^{m-m'}$ values, and the fraction of these that lie in $\Iq$ ranges from $59/5^6$ at $q=181$ to $16/5^4$ at $q=101$.  If the five conditions were independent, the expected number of surviving classes would be about $0.001$ (\cref{rem:whyfive}).

\Cref{sec:control} applies the same computation to the fibres of $\varphi$ above two rational points of the twisted equation $X^5+2Y^2=Z^7$ ($\eta=-1$ and $\eta=243$).  Each of these fibres is an octic field $K_8$ not isomorphic to $\Lo$, and over $K_{24}=K_8(b)$ the element defined as in~\eqref{eq:E} exists, so its class must satisfy every condition.  The sieve keeps exactly one class, the class of $E$.  This tests the conditions and their implementation on fibres where the answer is known.

\subsection{Relation to earlier work}\label{sec:related}

The field $\Lt$, and the idea of a factorization into fifth powers over it, are due to Putz.  In~\cite[\S4.5.2, pp.~150--152]{Putz} he considers the compositum of $\Lo$ with the cubic field $\Q[U]/(U^3+8U^2+56U+560)$.  Since $U^3+8U^2+56U+560=40\,\psi(U/10)$, this is $\Lt$, with $10b$ as the root of the cubic.  Putz writes $r$ for our $\vt$, and $\theta$ for $10b$.  For a solution with $\Aeta\isom\Lo$ he puts $w=10\vt Z$~\cite[Lemma~4.38]{Putz} and divides $w$ and $Z$ by their greatest common divisor in $\Lo$ to obtain $w_0,z_0$.  He shows that the cubic form $g(U,V)=U^3+8U^2V+56UV^2+560V^3$ satisfies $g(w_0,z_0)=\alpha y_0^5$, with $\alpha$ and $y_0$ in the ring of integers of $\Lo$ and $\alpha$ divisible only by primes above $2$, $5$ and $7$~\cite[Proposition~4.39]{Putz}.  This uses $5\mid X$ and the triviality of the class group of $\Lo$.  Assuming that the class group of $\Lt$ is trivial, and remarking that a class number prime to $5$ may suffice, he writes the linear factor $g_1(w_0,z_0)=w_0-10bz_0$ as $\alpha_1\beta_1^5$, with $\alpha_1$ divisible only by primes above $2$, $5$ and $7$.  He thereby reduces the problem to rational points on finitely many curves of genus $2$ over $\Lt$, a route he did not pursue.  Our element is closely related to his: $E=g_1(w,Z)\,g(w,Z)^3/(8Z^{10})$, so that, modulo fifth powers, $E$ is $4\,g_1(w_0,z_0)\,g(w_0,z_0)^3$ (\cref{rem:putzE}).

What is new here is the following.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item The factor $\psi(\vt)^3$, which makes the norm of $E$ a known class, the class of $2$ in $\Lo^\times/\Lo^{\times5}$ (\cref{prop:D2}).  In Putz's normalization the norm of $g_1(w_0,z_0)$ is $g(w_0,z_0)=\alpha y_0^5$, whose class, that of $\alpha$, is unknown.
\item A direct proof that the class of $E$ lies in $\Sel$ (\cref{prop:D1}), which uses only that $X$ and $Z$ are coprime: it needs neither the class number of $\Lo$ nor $5\mid X$.
\item The valuations of $E$ at the primes above $2$ and $5$ (\cref{sec:local}), derived from the isomorphism $\Aeta\isom\Lo$ alone, without Putz's congruence conditions.
\item The use of auxiliary primes in the descent.  Putz used his local description of $\Aeta$ at primes dividing $XYZ$ (\cref{prop:A1}) to exclude $q\mid XYZ$ and restrict $\eta$ modulo $q$ for $q=11$ and $197$~\cite[Theorem~4.34(v),(vi)]{Putz}.  Here the same description restricts the fifth-power residue symbols of $E$ at sixteen primes, and a computation eliminates every class (\cref{sec:aux,sec:selmer,sec:sieve}).
\item A proof, without the generalized Riemann hypothesis, that $\Lt$ has class number $1$ (\cref{app:classnumber}), which Putz assumed in the approach recalled above.
\end{enumerate}
Our proof of \cref{thm:L8} is a descent of a familiar kind: the class of $E$ lies in a finite group, local conditions cut out a subset of it, and one shows that this subset is empty.  For the descent map on cyclic covers of the projective line see Poonen and Schaefer~\cite{PS97}.  In the partial descent of Siksek and Stoll~\cite{SS12} for $x^3+y^4+z^5=0$ and the two-cover descent of Bruin and Stoll~\cite{BS09}, sets of this kind are shown to be empty in order to prove that a curve has no rational points.  They also appear in the working paper of Dahmen and Siksek on $x^5+y^3=z^7$~\cite{DahmenSiksek}.  As in those descents, the norm class of $E$ is known in advance, so that the norm gives a fixed affine condition.  The same finishing method, a fifth-power descent completed by residue symbols at auxiliary primes, is used in our treatment of $x^5+y^3=z^7$~\cite[\S3]{Jaswal357}, for a septic field left by the reduction there.

\subsection{The inputs of the proof}\label{sec:assumed}

The proof of \cref{thm:main} rests on the following.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item Putz's Theorem~4.33~\cite{Putz} (\cref{thm:putz}).  It is part of a doctoral thesis and has not appeared in a refereed journal.  Its proof rests on local computations and elliptic-curve Chabauty computations in \textsc{Magma}, and on Hunter searches run with a C++ program, none of which we have repeated.  Putz's \textsc{Magma} scripts for the proofs of his Chapter~4, with their outputs, are public~\cite{PutzEtale}, and so is his program for the Hunter searches~\cite{PutzHunter}.  The scripts do not ask \textsc{Magma} for class group bounds that assume the generalized Riemann hypothesis.  They compute $2$-Selmer groups, rank bounds and Mordell--Weil subgroups of elliptic curves over number fields, which rest on class group and unit computations, and neither the thesis nor the scripts say whether these were proved.  The repository of these scripts names \textsc{Magma} V2.28-8 as compatible, and Elsenhans and Voight report that for some time before V2.29 a bug disabled the saturation step with which \textsc{Magma}'s default class group computation confirms its result, although they consider it unlikely that a wrong answer was returned~\cite{EV25}.
\item A criterion of Belabas, Diaz y Diaz and Friedman~\cite[Theorem~5.1]{BDF08}, deduced from Weil's explicit formula~\cite{Weil52} in the form given by Poitou~\cite{Poitou}, under which the prime ideals of small norm generate the class group of a number field.  It assumes no hypothesis on the zeros of $L$-functions~\cite[\S5]{BDF08}.  With it and with computations of the kind described in (iii), we prove in \cref{app:classnumber} that the class number of $\Lt$ is $1$ (\cref{thm:classnumber}).
\item Explicit computations with PARI/GP~\cite{PARI} and Python.  Each is stated in the text as a numbered lemma, proposition, theorem or displayed identity, or as one of the steps (a)--(c) of \cref{app:cn-computation}.  The data of the sieve are printed in \cref{app:data}, and the coefficients used for \cref{thm:classnumber} in \cref{tab:aj}.  The generators of the $665\,770$ prime ideals of \cref{app:classnumber} are too many to print, and the deposited programs~\cite{Companion257} find each of them again and check it as in \cref{app:cn-computation}(c), in about an hour.  \Cref{app:computations} lists the computations and says which were repeated by separately written programs.
\end{enumerate}
\Cref{thm:L8,thm:main} have been formalized in Lean~4 with Mathlib~\cite{Lean257}, following the proof given here, with \cref{thm:sieve} checked from the data printed in \cref{app:data}.  The formal statements take two hypotheses: Putz's theorem, for \cref{thm:main} only, and the absence of elements of order~$5$ in the class group of $\Lt$, a consequence of \cref{thm:classnumber}, whose proof in \cref{app:classnumber} is not formalized.  The formal proofs use only Lean's standard axioms.

\subsection{Plan of the paper}

\Cref{sec:putz} states Putz's theorem and describes the fields $\Lo$ and $\Lt$.  \Cref{sec:descent} shows that the class of $E$ lies in $\Sel$ and computes its norm to $\Lo$, \cref{sec:local} computes the valuations of $E$ at the primes above $2$ and $5$, and \cref{sec:aux} gives the conditions at the auxiliary primes.  \Cref{sec:selmer} describes the group $\Sel$ and states the class number of $\Lt$, and \cref{sec:sieve} carries out the sieve and proves \cref{thm:L8}.  \Cref{sec:control} shows, on two fibres of $\varphi$ above points of a twisted equation, that the conditions keep a class that exists.  \Cref{app:data} prints the data, \cref{app:classnumber} proves that the class number of $\Lt$ is $1$, and \cref{app:computations} describes the computations.  \Cref{tab:notation} lists the main notation.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}>{$}l<{$}>{\raggedright\arraybackslash}p{0.78\textwidth}@{}}
\toprule
\text{Symbol} & Meaning \\
\midrule
X,Y,Z & a solution of~\eqref{eq:main}; $(X,Y,Z)=(y,x,z)$ for $x^2+y^5=z^7$ \\
\eta & $X^5/Z^7$ \\
\psi,\ \Psi & $25t^3+20t^2+14t+14$ and $10t^4+4t^3+2t^2+2t-1$, with $4t^5\psi-(4t-1)=\Psi^2$ \\
\feta,\ \Aeta & $4t^5\psi(t)-\eta(4t-1)$; the algebra $\Q[t]/(\feta)$ \\
h,\ a,\ \Lo & the octic polynomial~\eqref{eq:L8}; a root of $h$; the field $\Q(a)$ \\
\vt & the root of $\feta$ in $\Lo$ given by an isomorphism $\Aeta\isom\Lo$ \\
b,\ \Lt & a root of $\psi$; the field $\Lo(b)$ of degree $24$ \\
E & $80000(\vt-b)\psi(\vt)^3\in\Lt$ \\
S & the twelve primes $\PT_1,\dots,\PT_{12}$ of $\Lt$ above $2$, $5$, $7$ (\cref{tab:Sprimes}) \\
\Sel & classes in $\Lt^\times/\Lt^{\times5}$ with valuation divisible by $5$ at every prime outside $S$ \\
B_1,\dots,B_{24} & the basis of $\Sel$ (\cref{prop:basis}, \cref{tab:B}) \\
u_1,\dots,u_{10} & $S$-units of $\Lo$ used for the norm condition (\cref{tab:u}) \\
\NM,\ \TT & the norm matrix and the coordinate vector of $2$ (\cref{sec:normdata}) \\
\cQ & the sixteen auxiliary primes (\cref{prop:A3}) \\
\sym_{\qQ} & the fifth-power residue symbol at a prime $\qQ$ of $\Lt$, with values in $\F_5$ \\
\Iq,\ \Mq & the allowed symbol vectors of $E$ at $q$; the symbols of $B_1,\dots,B_{24}$ at $q$ \\
\bottomrule
\end{tabular}
\vspace{3pt}
\caption{Main notation.}\label{tab:notation}
\end{table}

\section{Putz's theorem and the fields \texorpdfstring{$\Lo$}{L8} and \texorpdfstring{$\Lt$}{L24}}\label{sec:putz}

This section states Putz's theorem and collects the facts about $\Lo$ and $\Lt$ that the later sections use: their degrees, signatures and discriminants (\cref{lem:fields}), the primes of $\Lt$ above $2$, $5$ and $7$ (\cref{lem:labels}), and the roots of $\psi$ over $\Qp5$ (\cref{lem:psi5}), on which the $5$-adic computations of \cref{sec:local} rest.

\subsection{The fibre algebra}

We keep the notation $\psi$, $\Psi$, $\feta$, $\Aeta$ of~\eqref{eq:psi}--\eqref{eq:Aeta}.  For a variable $s$ put $f_s(t)=4t^5\psi(t)-s(4t-1)$.

\begin{lemma}\label{lem:disc}
The discriminant of $f_s$ with respect to $t$ is $-2^{28}\cdot5^{12}\cdot7^7\cdot s^4(s-1)^4$.  In particular, for $\eta\in\Q\smallsetminus\{0,1\}$ the polynomial $\feta$ is separable of degree $8$, and $\Aeta$ is an \'etale $\Q$-algebra of dimension $8$.
\end{lemma}

\begin{proof}
A direct computation (\cref{app:computations}) gives this formula, which agrees with~\cite[Lemma~4.4]{Putz}.  The leading coefficient of $f_s$ is $100$, so $\feta$ has degree $8$.  For $\eta\notin\{0,1\}$ the discriminant is nonzero, so $\feta$ is separable, and a separable polynomial defines an \'etale algebra.
\end{proof}

A solution of~\eqref{eq:main} in our sense is what Putz~\cite[\S1.1 and \S4.1]{Putz} calls a nontrivial solution, written $(x,y,z)$ there.  He attaches to it $\eta=X^5/Z^7$ and the algebra $\Q[t]/(\varphi_0(t)-\eta\varphi_\infty(t))$ with $\varphi_0(t)=4t^5\psi(t)$ and $\varphi_\infty(t)=4t-1$, which is our $\Aeta$, and proves:

\begin{theorem}[Putz {\cite[Theorem~4.33, p.~141]{Putz}}]\label{thm:putz}
Let $(X,Y,Z)$ be a solution of~\eqref{eq:main}.  Then $\Aeta$ is isomorphic to the field $\Lo=\Q[x]/(h(x))$ of~\eqref{eq:L8}.
\end{theorem}

\begin{remark}\label{rem:putzinputs}
This is the only result of~\cite{Putz} that we use.  The congruence conditions of~\cite[Theorem~4.34 and Corollary~4.35]{Putz} play no role: \cref{prop:five} below recovers $5\nmid YZ$ from the isomorphism $\Aeta\isom\Lo$ alone, and the valuation of $E$ at the prime above $2$ follows from the norm identity of \cref{prop:D2} (\cref{lem:two}).

The thesis states its $2$-adic conditions twice, and the two statements differ.  In its cases (a) and (b), \cite[Theorem~4.2(i)]{Putz} has $Z\equiv3$ and $Z\equiv7\pmod8$, where~\cite[Theorem~4.34(i)]{Putz} has $Z\equiv5$ and $Z\equiv1\pmod8$.  The proof of~\cite[Theorem~4.34(i)]{Putz} describes the two cases by $v_2(1-\eta)=2$ with $1-\eta\equiv5$ modulo squares, and by $v_2(1-\eta)\ge4$ with $1-\eta\equiv1$ modulo squares.  In both cases $v_2(1-\eta)>0$, so $Z$ is odd, because $1-\eta=Y^2/Z^7$ and $Y$, $Z$ are coprime.  Then $1-\eta$ is $Z$ times a square in $\Qp2$, and the two cases give $Z\equiv5$ and $Z\equiv1\pmod8$, as in~\cite[Theorem~4.34(i)]{Putz}.  So the congruences in~\cite[Theorem~4.2(i)]{Putz} appear to be misprints.
\end{remark}

\subsection{The fields}\label{sec:fields}

Let $a$ be a root of $h$, so that $\Lo=\Q(a)$, and let $b$ be a root of $\psi$ in an algebraic closure of $\Lo$.

\begin{lemma}\label{lem:fields}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item The polynomial $h$ is irreducible.  The field $\Lo$ has signature $(2,3)$ and discriminant $-2^{14}\cdot5^{6}\cdot7^{7}$, and the index of $\Z[a]$ in the ring of integers of $\Lo$ is $2^7\cdot5\cdot41$.
\item The primes $2$, $5$, $7$ factor in $\Lo$ as
\[
2=\pe_2^{8},\qquad 5=\pe_A^{5}\,\pe_B\,\pe_C^{2},\qquad 7=\pe_7\,\pe_7'^{\,7},
\]
where all the primes shown have residue degree $1$.
\item The polynomial $\psi$ is irreducible over $\Lo$.  Hence $\Lt=\Lo(b)$ has degree $24$, and for $t\in\Lo$
\begin{equation}\label{eq:normpsi}
\Norm{\Lt/\Lo}{t-b}=(t-b_1)(t-b_2)(t-b_3)=\psi(t)/25,
\end{equation}
where $b_1,b_2,b_3$ are the roots of $\psi$.
\item The field $\Lt$ has signature $(2,11)$ and discriminant $-2^{44}\cdot5^{20}\cdot7^{23}$.  The element $5b$ is an algebraic integer, a root of $x^3+4x^2+14x+70$.
\end{enumerate}
\end{lemma}

\begin{proof}
Parts (a), (b) and the discriminant in (d) are computations with PARI/GP, listed in \cref{app:computations}: \texttt{nfinit} and \texttt{idealprimedec} compute the rings of integers and the prime decompositions, and \texttt{nfcertify} proves that the computed integral bases are bases of the rings of integers (we then call the maximal orders certified).  For (c): the coefficients $20$, $14$, $14$ of $\psi$ are even, $14$ is not divisible by $4$ and $25$ is odd, so $\psi$ is Eisenstein at $2$ and $\Q(b)$ is a cubic field.  If $\psi$ were reducible over $\Lo$, it would have a root there, and the cubic field $\Q(b)$ would be a subfield of the octic field $\Lo$, which is impossible as $3\nmid8$.  Since the roots of $\psi$ are the conjugates of $b$ over $\Lo$, \eqref{eq:normpsi} follows.  For (d): $\psi$ has negative discriminant $-2^2\cdot5^7\cdot7$, so it has one real root.  Each of the two real embeddings of $\Lo$ therefore extends to exactly one real embedding of $\Lt$, and $\Lt$ has $2$ real and $(24-2)/2=11$ pairs of complex embeddings.  Finally $5\,\psi(x/5)=x^3+4x^2+14x+70$.
\end{proof}

We will use the following norms from $\Q(b)$ to $\Q$, all read off from $\psi$ (or its resultants):
\begin{equation}\label{eq:bnorms}
\Norm{}{b}=-\tfrac{14}{25},\qquad \Norm{}{1-4b}=\tfrac{64\,\psi(1/4)}{25}=49,\qquad \Norm{}{\psi'(b)}=2^2\cdot5^5\cdot7,
\end{equation}
together with $\psi(0)=14$ and $\psi(1/4)=5^2\cdot7^2/2^6$.

\subsection{The primes of \texorpdfstring{$\Lt$}{L24} above 2, 5 and 7}\label{sec:Sprimes}

For a prime $\PT$ of $\Lt$ above a rational prime $p$, with $\pe=\PT\cap\Lo$, we call the triple
\[
\big(e(\PT/p),\ f(\PT/p),\ e(\pe/p)\big)
\]
the \emph{label} of $\PT$.

\begin{lemma}\label{lem:labels}
There are twelve primes of $\Lt$ above $2$, $5$ and $7$, with the following labels:
\begin{center}
\begin{tabular}{@{}cl@{}}
\toprule
$p$ & labels of the primes of $\Lt$ above $p$\\
\midrule
$2$ & $(24,1,8)$\\
$5$ & $(1,1,1)$, $(2,1,1)$, $(5,1,5)$, $(10,1,5)$, and $(2,1,2)$ three times\\
$7$ & $(1,1,1)$, $(2,1,1)$, $(7,1,7)$, $(14,1,7)$\\
\bottomrule
\end{tabular}
\end{center}
In particular the prime $\pe_C$ of $\Lo$ above $5$ splits into three primes of $\Lt$, each of ramification index and residue degree $1$ over $\pe_C$.  So $\psi$ splits completely over the completion $\Lop{\pe_C}$.
\end{lemma}

\begin{proof}
The labels are computed by \texttt{idealprimedec} (\cref{app:computations}).  They can also be seen by hand from the local structure of $\psi$ and $\Lo$.  Since $\Lt=\Lo\otimes_\Q\Q(b)$, for each prime $p$ we have $\Lt\otimes\Qp{p}=(\Lo\otimes\Qp{p})\otimes_{\Qp{p}}(\Q(b)\otimes\Qp{p})$.  At $2$, $\psi$ is Eisenstein and $\Lo\otimes\Qp2$ is a totally ramified field of degree $8$.  The ramification indices $3$ and $8$ are coprime, so the tensor product is a field with $e=24$.  At $5$, $\Q(b)\otimes\Qp5=\Qp5\times\Qp5(b_2)$ with $\Qp5(b_2)$ ramified quadratic (\cref{lem:psi5} below), and $\Lo\otimes\Qp5=\Lop{\pe_A}\times\Lop{\pe_B}\times\Lop{\pe_C}$ with $\Lop{\pe_B}=\Qp5$ and $\Lop{\pe_A}$, $\Lop{\pe_C}$ totally ramified of degrees $5$ and $2$.  The factors are $\Lop{\pe_B}\otimes\Qp5$ (label $(1,1,1)$), $\Lop{\pe_B}\otimes\Qp5(b_2)$ (label $(2,1,1)$), $\Lop{\pe_A}\otimes\Qp5$ (label $(5,1,5)$), $\Lop{\pe_A}\otimes\Qp5(b_2)$ (a field with $e=10$, label $(10,1,5)$), $\Lop{\pe_C}\otimes\Qp5$ (label $(2,1,2)$), and $\Lop{\pe_C}\otimes\Qp5(b_2)$.  For the last one, $\Lop{\pe_C}\isom\Qp5(b_2)$, so it is a product of two fields, each isomorphic to $\Lop{\pe_C}$ (as the labels computed by \texttt{idealprimedec} also show).  Indeed, $h(y-3)=y^8-20y^7+140y^6-420y^5+490y^4-28y^3-420y^2+420y-175$ has $5$-adic Newton polygon with vertices $(0,2)$, $(1,1)$, $(3,0)$, $(8,0)$, so its two roots of valuation $1/2$, which generate $\Lop{\pe_C}$, satisfy $y^2=15u$ with $u\equiv1$ modulo the maximal ideal (the terms $420y$ and $-28y^3$ dominate), and $\Lop{\pe_C}=\Qp5(\sqrt{15})$; and since $b_1\in\Qp5$ and $\disc\psi=25^2\psi'(b_1)^2(b_2-b_3)^2$, we have $\Qp5(b_2)=\Qp5(\sqrt{\disc\psi})=\Qp5(\sqrt{-35})=\Qp5(\sqrt{15})$, because $-35/15=-7/3\equiv1\pmod5$ is a square in $\Qp5$.  At $7$, $\psi$ has one root in $\Zp7$ and two roots generating a ramified quadratic extension, and $\Lo\otimes\Qp7$ is the product of $\Qp7$ and a totally ramified field of degree $7$.  The four products give the four labels.
\end{proof}

We number the twelve primes $\PT_1,\dots,\PT_{12}$ as in \cref{tab:Sprimes}.  Each $\PT_i$ is generated by the element $B_i$ of \cref{tab:B} (\cref{prop:basis}(i)).  The two primes above $5$ with labels $(1,1,1)$ and $(2,1,1)$ are $\PT_3$ and $\PT_5$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}c c c@{\qquad\qquad}c c c@{}}
\toprule
prime & $p$ & label & prime & $p$ & label\\
\midrule
$\PT_{1}$ & $2$ & $(24,1,8)$ & $\PT_{7}$ & $5$ & $(5,1,5)$\\
$\PT_{2}$ & $5$ & $(2,1,2)$ & $\PT_{8}$ & $5$ & $(2,1,2)$\\
$\PT_{3}$ & $5$ & $(1,1,1)$ & $\PT_{9}$ & $7$ & $(1,1,1)$\\
$\PT_{4}$ & $5$ & $(2,1,2)$ & $\PT_{10}$ & $7$ & $(7,1,7)$\\
$\PT_{5}$ & $5$ & $(2,1,1)$ & $\PT_{11}$ & $7$ & $(14,1,7)$\\
$\PT_{6}$ & $5$ & $(10,1,5)$ & $\PT_{12}$ & $7$ & $(2,1,1)$\\
\bottomrule
\end{tabular}
\vspace{3pt}
\caption{The primes $\PT_i=B_i\mathcal O_{\Lt}$ of $\Lt$ above $2$, $5$ and $7$ and their labels $(e(\PT_i/p),f(\PT_i/p),e(\PT_i\cap\Lo/p))$.}\label{tab:Sprimes}
\end{table}

From now on $v_5$ denotes the valuation on an algebraic closure of $\Qp5$ with $v_5(5)=1$.

\begin{lemma}\label{lem:psi5}
Over $\Qp5$, the polynomial $\psi$ has exactly one root $b_1\in\Zp5$; it satisfies $b_1\equiv-1\pmod5$, $v_5(4b_1-1)=2$ and $v_5(\psi'(b_1))=0$.  The other two roots $b_2$, $b_3$ have $v_5(b_2)=v_5(b_3)=-1$ and $v_5(b_2-b_3)=3/2$, and $\Qp5(b_2)=\Qp5(b_3)$ is a ramified quadratic extension of $\Qp5$.
\end{lemma}

\begin{proof}
The $5$-adic valuations of the coefficients of $\psi$ at $t^0,t^1,t^2,t^3$ are $0,0,1,2$, so the Newton polygon has vertices $(0,0)$, $(1,0)$, $(3,2)$: one root of valuation $0$ and two of valuation $-1$.  Modulo $5$, $\psi\equiv14(t+1)$, so the unit root is a simple root modulo $5$, lies in $\Zp5$ by Hensel's lemma, and is $\equiv-1$.  Since $\prod_i(1-4b_i)=49$ is a $5$-adic unit and $v_5(1-4b_2)=v_5(1-4b_3)=-1$, we get $v_5(1-4b_1)=2$.  Next, $\psi'(b_1)=25(b_1-b_2)(b_1-b_3)$ has valuation $2-1-1=0$.  From $\disc\psi=-2^2\cdot5^7\cdot7=25^4\prod_{i<j}(b_i-b_j)^2$ we get $7=8+2(-1-1+v_5(b_2-b_3))$, so $v_5(b_2-b_3)=3/2$.  As $b_3=-4/5-b_1-b_2\in\Qp5(b_2)$ and $v_5(b_2-b_3)\notin\Z$, the extension $\Qp5(b_2)/\Qp5$ is ramified of degree $2$.
\end{proof}

\section{The descent element and its norm}\label{sec:descent}

A solution with $\Aeta\isom\Lo$ gives an element $E$ of $\Lt$ whose class modulo fifth powers lies in a finite group $\Sel$ (\cref{prop:D1}) and whose norm to $\Lo$ is $2$ times a fifth power (\cref{prop:D2}).  The first fact reduces the problem to finitely many classes, and the second gives the norm condition (N) of \cref{sec:sieve}.

Let $S$ be the set of the twelve primes of $\Lt$ above $2$, $5$ and $7$, and let
\begin{equation}\label{eq:Sel}
\Sel=\bigl\{\alpha\in\Lt^\times/\Lt^{\times5}\ :\ v_{\PT}(\alpha)\equiv0\pmod5\ \text{for every prime }\PT\notin S\bigr\},
\end{equation}
where $v_{\PT}$ is the normalized valuation of $\PT$ ($v_\PT(\Lt^\times)=\Z$).  The group $\Sel$ is a finite-dimensional vector space over $\F_5$ (\cref{sec:selmer}).

Suppose $(X,Y,Z)$ is a solution with $\Aeta\isom\Lo$.  Fix such an isomorphism and let $\vt\in\Lo$ be the image of the class of $t$.  Then $\vt$ generates $\Lo$, and~\eqref{eq:theta} holds.  The next proposition uses much less: only coprime nonzero integers $X$, $Z$ and a root $\vt$ of $\feta$ in a number field containing $b$.  \Cref{sec:control} uses this generality.

\needspace{5\baselineskip}
\begin{proposition}\label{prop:D1}
Let $X,Z$ be coprime nonzero integers and $\eta=X^5/Z^7$.  Let $K$ be a number field containing $b$ and an element $\vt$ with $\feta(\vt)=0$, and put $E=80000(\vt-b)\psi(\vt)^3\in K$.  Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item $\psi(\vt)\ne0$ and $\vt\ne b$, so $E\ne0$;
\item $v_\PT(E)\equiv0\pmod5$ for every prime $\PT$ of $K$ not above $2$, $5$ or $7$;
\item $v_\PT(E)=0$ for every prime $\PT$ of $K$ above a prime $p\notin\{2,5,7\}$ with $p\nmid XZ$.
\end{enumerate}
In particular, if $(X,Y,Z)$ is a solution with $\Aeta\isom\Lo$ and $\vt\in\Lo$ is as above, then the class of $E$ lies in $\Sel$.
\end{proposition}

\begin{proof}
Since $\feta(\vt)=0$, the element $\vt$ satisfies~\eqref{eq:theta}.  (i) If $\psi(\vt)=0$ then~\eqref{eq:theta} gives $\eta(4\vt-1)=0$, so $\vt=1/4$.  But $\psi(1/4)=5^2\cdot7^2/2^6\ne0$.  Hence $\psi(\vt)\ne0$, and so $\vt\ne b$.

For (ii) and (iii), let $\PT$ be a prime of $K$ above $p\notin\{2,5,7\}$, write $v=v_\PT$ and $e=v(p)$.  Since $5b$ is integral and $p\ne5$, $b$ is $\PT$-integral, and so are $1-4b$ and $\psi'(b)$.  Their norms to $\Q$ in~\eqref{eq:bnorms} are prime to $p$, so all three are units at every prime above $p$: an element that is integral at every prime above $p$ and whose norm is prime to $p$ is a unit at each of these primes.  Write $\psi(t)=25(t-b)\psi_1(t)$, where
\[
\psi_1(t)=t^2+\big(b+\tfrac45\big)t+\big(b^2+\tfrac45b+\tfrac{14}{25}\big)\in\Q(b)[t]
\]
has $\PT$-integral coefficients and $\psi_1(b)=\psi'(b)/25$, a $\PT$-unit.  Finally $v(\eta)=e\,(5v_p(X)-7v_p(Z))$, and at most one of $v_p(X)$, $v_p(Z)$ is positive.

\emph{Case $p\nmid Z$.}  Then $v(\eta)=5e\,v_p(X)\ge0$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item $v(\vt)\ge0$.  Otherwise $v(\psi(\vt))=3v(\vt)$, as $25\vt^3$ has strictly smaller valuation than the other three terms of $\psi(\vt)$, and $v(4\vt-1)=v(\vt)$.  Then~\eqref{eq:theta} gives $8v(\vt)=v(\eta)+v(\vt)$, so $7v(\vt)=v(\eta)\ge0$, a contradiction.
\item $v(4\vt-1)=0$.  Otherwise $\vt\equiv1/4\pmod\PT$, so $\vt$ is a unit and $\psi(\vt)\equiv\psi(1/4)$ is a unit.  The left side of~\eqref{eq:theta} is then a unit, while the right side has positive valuation.
\item Hence $5v(\vt)+v(\psi(\vt))=v(\eta)$, that is,
\[
5v(\vt)+v(\vt-b)+v(\psi_1(\vt))=v(\eta),
\]
and the three terms on the left are $\ge0$, since $\vt$, $b$ and the coefficients of $\psi_1$ are $\PT$-integral.
\item At most one of these three terms is positive.  If $v(\vt)>0$ then $\vt-b\equiv-b$ and $\psi(\vt)\equiv\psi(0)=14$ are units, so $v(\vt-b)=v(\psi_1(\vt))=0$.  If $v(\vt-b)>0$ then $\vt\equiv b$ is a unit and $\psi_1(\vt)\equiv \psi_1(b)$ is a unit.
\end{enumerate}
So $v(\vt-b)$ and $v(\psi(\vt))=v(\vt-b)+v(\psi_1(\vt))$ both lie in $\{0,v(\eta)\}\subset5\Z$.  As $v(80000)=0$, we get $v(E)=v(\vt-b)+3v(\psi(\vt))\equiv0\pmod5$, and $v(E)=0$ if moreover $p\nmid X$, because then $v(\eta)=0$.

\emph{Case $p\mid Z$.}  Then $p\nmid X$, and $v(\eta)=-7em$ with $m=v_p(Z)\ge1$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item If $v(\vt)\ge0$, the left side of~\eqref{eq:theta} is integral, so $v(4\vt-1)\ge7em>0$.  Then $\vt\equiv1/4$, so $\vt-b\equiv(1-4b)/4$ and $\psi(\vt)\equiv\psi(1/4)$ are units, and $v(E)=0$.
\item If $v(\vt)<0$, then as before $v(\psi(\vt))=3v(\vt)$ and $v(4\vt-1)=v(\vt)$, and~\eqref{eq:theta} gives $7v(\vt)=v(\eta)=-7em$, so $v(\vt)=-em$.  Then $v(\vt-b)=-em$ and $v(\psi(\vt))=-3em$, so $v(E)=-10em\equiv0\pmod5$.
\end{enumerate}
This proves (ii) and (iii).  The last assertion is (ii) applied to $K=\Lt$.
\end{proof}

\needspace{5\baselineskip}
\begin{proposition}\label{prop:D2}
For every $\vt\in\Lo$ with $\psi(\vt)\ne0$,
\[
\Norm{\Lt/\Lo}{80000\,(\vt-b)\,\psi(\vt)^3}=2^{21}\cdot5^{10}\cdot\psi(\vt)^{10}=2\cdot\big(2^4\cdot5^2\cdot\psi(\vt)^2\big)^5 .
\]
In particular $\Norm{\Lt/\Lo}{E}\equiv2$ modulo $\Lo^{\times5}$.
\end{proposition}

\begin{proof}
By~\eqref{eq:normpsi}, $\Norm{\Lt/\Lo}{\vt-b}=\psi(\vt)/25$, while $80000=2^7\cdot5^4$ and $\psi(\vt)$ lie in $\Lo$, so their norms are their cubes.  Hence the norm is $80000^3\cdot(\psi(\vt)/25)\cdot\psi(\vt)^9=2^{21}\cdot5^{10}\cdot\psi(\vt)^{10}$.
\end{proof}

\begin{remark}\label{rem:putzE}
In the notation of~\cite[\S4.5.2]{Putz} recalled in \cref{sec:related}, put $w=10\vt Z$.  Then $g_1(w,Z)=w-10bZ=10Z(\vt-b)$ and $g(w,Z)=w^3+8w^2Z+56wZ^2+560Z^3=40Z^3\psi(\vt)$, so
\[
E=\frac{g_1(w,Z)\,g(w,Z)^3}{8Z^{10}} .
\]
Here $80000=10\cdot40^3/8$, and the factor $1/8$ turns the power $2^{10}$ in $10\cdot40^3=2^{10}\cdot5^4$ into the power $2^7$ chosen in \cref{sec:idea}.  The product $g_1g^3$ is homogeneous of degree $10$, so if $w=dw_0$ and $Z=dz_0$ with $d\in\Lo^\times$, then modulo fifth powers $E$ is $4\,g_1(w_0,z_0)\,g(w_0,z_0)^3$, that is, Putz's linear factor $g_1(w_0,z_0)$ multiplied by the element $4\,g(w_0,z_0)^3$ of $\Lo$.  Since $\Norm{\Lt/\Lo}{g_1(w_0,z_0)}=g(w_0,z_0)$, the norm of $g_1(w_0,z_0)g(w_0,z_0)^3$ is $g(w_0,z_0)^{10}$, which is why the class of the norm of $E$ does not depend on the solution.
\end{remark}

\section{The valuations of \texorpdfstring{$E$}{E} at the primes above 2 and 5}\label{sec:local}

At the prime of $\Lt$ above $2$ the valuation of $E$ modulo $5$ follows from the norm identity (\cref{lem:two}).  At the seven primes above $5$ the values are the same for every solution (\cref{prop:five}) and give the condition (V) of \cref{sec:sieve}.  Without (V) the sieve does not eliminate every class (\cref{rem:robust}(d)).

\subsection{The prime above 2}

\begin{lemma}\label{lem:two}
Let $\PT_1$ be the prime of $\Lt$ above $2$.  For every $\vt\in\Lo$ with $\psi(\vt)\ne0$,
\[
v_{\PT_1}\big(80000\,(\vt-b)\,\psi(\vt)^3\big)\equiv3\pmod5 .
\]
\end{lemma}

\begin{proof}
As $\PT_1$ is the only prime of $\Lt$ above $2$ and $f(\PT_1/2)=1$, we have $v_{\PT_1}(\alpha)=v_2\big(\Norm{\Lt/\Q}{\alpha}\big)$ for $\alpha\in\Lt^\times$.  By \cref{prop:D2},
\[
\Norm{\Lt/\Q}{E}=\Norm{\Lo/\Q}{2^{21}\cdot5^{10}\cdot\psi(\vt)^{10}}=2^{168}\cdot5^{80}\cdot\Norm{\Lo/\Q}{\psi(\vt)}^{10},
\]
so $v_{\PT_1}(E)=168+10\,v_2\big(\Norm{\Lo/\Q}{\psi(\vt)}\big)\equiv168\equiv3\pmod5$.
\end{proof}

So the norm condition (N) of \cref{sec:sieve} already fixes the valuation at $\PT_1$ (\cref{rem:robust}(a)).

\subsection{The primes above 5}

Recall from \cref{lem:fields,lem:labels,lem:psi5} the primes $\pe_A,\pe_B,\pe_C$ of $\Lo$ above $5$, with ramification indices $5$, $1$, $2$, and the roots $b_1\in\Zp5$ and $b_2,b_3$ of $\psi$ over $\Qp5$.  For a prime $\PT$ of $\Lt$ above $5$ we have $v_\PT(\alpha)=e(\PT/5)\,v_5(\alpha)$, where $\alpha$ is viewed in the completion $\Ltp{\PT}$ and $v_5$ is extended to it.

\begin{proposition}\label{prop:five}
Let $(X,Y,Z)$ be a solution with $\Aeta\isom\Lo$, and let $\vt$ and $E$ be as in \cref{sec:descent}.  Then $5\nmid YZ$.  Put $n=v_5(\eta)=5v_5(X)\ge0$.  The valuations of $E$ at the seven primes of $\Lt$ above $5$ are
\begin{center}
\begin{tabular}{@{}lccccc@{}}
\toprule
label of $\PT$ & $(1,1,1)$ & $(2,1,1)$ & $(5,1,5)$ & $(10,1,5)$ & $(2,1,2)$, three primes\\
\midrule
$v_\PT(E)$ & $4n+12$ & $6n+18$ & $20$ & $30$ & $6n+30$, $8n+35$, $6n+35$\\
$v_\PT(E)\bmod5$ & $2$ & $3$ & $0$ & $0$ & $0$, $0$, $0$\\
\bottomrule
\end{tabular}
\end{center}
With the numbering of \cref{tab:Sprimes}: $v_{\PT_3}(E)\equiv2$, $v_{\PT_5}(E)\equiv3$, and $v_{\PT_i}(E)\equiv0\pmod5$ for $i\in\{2,4,6,7,8\}$.
\end{proposition}

The proof uses the hypothesis $\Aeta\isom\Lo$ only through the fact that $\vt$ generates $\Lo$, so that
\begin{equation}\label{eq:L8Q5}
\Lo\otimes\Qp5\isom\Qp5[t]/(\feta),\qquad t\mapsto\vt .
\end{equation}
The left side is the product of the three fields $\Lop{\pe_A}$, $\Lop{\pe_B}=\Qp5$, $\Lop{\pe_C}$, of degrees $5$, $1$, $2$ and ramification indices $5$, $1$, $2$.  Under~\eqref{eq:L8Q5} the image $\vt_\pe$ of $\vt$ in $\Lop{\pe}$ generates $\Lop{\pe}$ and is a root of $\feta$.  Its minimal polynomial over $\Qp5$ is an irreducible factor of $\feta$ of degree $[\Lop{\pe}:\Qp5]$, and different primes give different factors.  We write $\vt_A,\vt_B,\vt_C$ for the images of $\vt$ in $\Lop{\pe_A},\Lop{\pe_B},\Lop{\pe_C}$.  From~\eqref{eq:theta}, since $v_5(4)=0$, for $\bullet\in\{A,B,C\}$
\begin{equation}\label{eq:v5theta}
v_5(\psi(\vt_\bullet))=v_5(\eta)+v_5(4\vt_\bullet-1)-5v_5(\vt_\bullet),\qquad \psi(\vt_\bullet)=25(\vt_\bullet-b_1)(\vt_\bullet-b_2)(\vt_\bullet-b_3).
\end{equation}

\begin{proof}
\emph{Step 1: $5\nmid Z$.}  Suppose $m=v_5(Z)\ge1$, so $5\nmid X$ and $v_5(\eta)=-7m$.  The $5$-adic valuations of the coefficients of $\feta=100t^8+80t^7+56t^6+56t^5-4\eta t+\eta$ at $t^8,t^7,t^6,t^5,t^1,t^0$ are $2,1,0,0,-7m,-7m$.  The points $(5,0)$, $(6,0)$, $(7,1)$ lie above the segment joining $(1,-7m)$ to $(8,2)$, so the Newton polygon has vertices $(0,-7m)$, $(1,-7m)$, $(8,2)$.  The second segment has length $7$ and slope $(7m+2)/7$, whose denominator in lowest terms is $7$.  So $\Qp5[t]/(\feta)$ has a factor field whose ramification index is divisible by $7$, whereas the factors of $\Lo\otimes\Qp5$ have ramification indices $5$, $1$, $2$.  This contradicts~\eqref{eq:L8Q5}.

So $5\nmid Z$ and $n=v_5(\eta)=5v_5(X)\ge0$.  We now determine $\vt_A,\vt_B,\vt_C$.

\emph{Step 2: the case $n>0$.}  The valuations of the coefficients are $2,1,0,0$ at $t^8,t^7,t^6,t^5$ and $n,n$ at $t^1,t^0$.  The Newton polygon has vertices $(0,n)$, $(5,0)$, $(6,0)$, $(8,2)$ (the point $(1,n)$ lies above the first segment and $(7,1)$ lies on the last).  So $\feta=g_Ag_Bg_C$ over $\Qp5$ with $\deg g_A=5$, $\deg g_B=1$, $\deg g_C=2$, and the roots of $g_A$, $g_B$, $g_C$ have valuations $n/5$, $0$, $-1$.  The algebra $\prod\Qp5[t]/(g_\bullet)$ has at least three factor fields, with equality only if every $g_\bullet$ is irreducible.  By~\eqref{eq:L8Q5} it has exactly three, of degrees $5,1,2$.  Hence $\vt_A$, $\vt_B$, $\vt_C$ are roots of $g_A$, $g_B$, $g_C$: $v_5(\vt_A)=n/5$, $\vt_B\in\Zp5^\times$, $v_5(\vt_C)=-1$.

\emph{Step 3: the case $n=0$.}  Now $\eta$ is a $5$-adic unit.  The Newton polygon has vertices $(0,0)$, $(6,0)$, $(8,2)$: six unit roots and two roots of valuation $-1$.  The two roots of valuation $-1$ form a factor of $\feta$ of degree $2$.  By~\eqref{eq:L8Q5} the corresponding factor of $\Qp5[t]/(\feta)$ is a product of some of the fields $\Lop{\pe}$, so it is $\Lop{\pe_C}$, the only one of degree $2$.  So $v_5(\vt_C)=-1$, while $\vt_B\in\Zp5^\times$ and $\vt_A$ is a unit generating the totally ramified quintic field $\Lop{\pe_A}$.  Modulo $5$,
\[
\feta\equiv t^6+t^5+\eta t+\eta=(t+1)(t^5+\eta)\equiv(t+1)(t+\eta)^5 ,
\]
so every unit root is congruent to $-1$ or to $-\eta$ modulo the maximal ideal.

For a unit root $\vt_\bullet\in\{\vt_A,\vt_B\}$ we have $v_5(\vt_\bullet-b_2)=v_5(\vt_\bullet-b_3)=-1$, so $v_5(\psi(\vt_\bullet))=v_5(\vt_\bullet-b_1)$, and~\eqref{eq:v5theta} gives $v_5(\psi(\vt_\bullet))=v_5(4\vt_\bullet-1)$.  Hence
\begin{equation}\label{eq:unitroots}
v_5(\vt_\bullet-b_1)=v_5(\psi(\vt_\bullet))=v_5(\vt_\bullet-\tfrac14)\qquad\text{for }\vt_\bullet\in\{\vt_A,\vt_B\}\text{ (when }n=0\text{)}.
\end{equation}
Put $F(s)=\feta(\tfrac14+s)=\sum_jc_js^j$.  Its roots are the numbers $\vt-\tfrac14$ for the roots $\vt$ of $\feta$, and all $c_j$ are $5$-integral.  The constant term $c_0=\feta(\tfrac14)=\psi(\tfrac14)/256=1225/16384$ has $v_5(c_0)=2$, and
\[
c_1=\feta'(\tfrac14)=\tfrac{823}{512}-4\eta=-\tfrac{1225}{512}-4(\eta-1).
\]
The product of the roots of $F$ is $c_0/100$, of valuation $0$, and the two roots coming from $\vt_C$ and its conjugate have valuation $-1$ each.  So the valuations $v_5(\vt-\frac14)$ of the six unit roots add up to $2$.

\emph{Step 4: $5\nmid Y$.}  Suppose $5\mid Y$.  Then $n=0$ and $v_5(1-\eta)=v_5(Y^2/Z^7)=2v_5(Y)\ge2$.  So $\eta\equiv1\pmod5$, and all six unit roots are $\equiv-1\equiv\frac14$ modulo the maximal ideal.  Thus $w_B=v_5(\vt_B-\frac14)$ is a positive integer ($\vt_B\ne\frac14$ as $c_0\ne0$), and $w_A=v_5(\vt_A-\frac14)$, the same for the five conjugates of $\vt_A$ over $\Qp5$, is a positive element of $\frac15\Z$ because $\Lop{\pe_A}$ has ramification index $5$.  From $w_B+5w_A=2$ we get $w_B=1$ and $w_A=\frac15$.  So $F$ has exactly one root of valuation $1$ and no root of larger valuation, and the first segment of its Newton polygon joins $(0,2)$ to $(1,1)$, so $v_5(c_1)=1$.  But $v_5(1225)=2$ and $v_5(\eta-1)\ge2$ give $v_5(c_1)\ge2$.  This contradiction shows $5\nmid Y$.

\emph{Step 5: the case $n=0$, continued.}  Now $5\nmid XYZ$, so $\eta\not\equiv0,1\pmod5$.  The factors $t+1$ and $(t+\eta)^5$ are coprime modulo $5$, so by Hensel's lemma the factor of $\feta$ with the six unit roots is the product over $\Qp5$ of a linear factor with root $\equiv-1$ and a quintic factor with roots $\equiv-\eta$.  Comparing degrees with $\Lop{\pe_B}$ and $\Lop{\pe_A}$, we get $\vt_B\equiv-1$ and $\vt_A\equiv-\eta$.  Hence $\vt_A\not\equiv\frac14$, that is, $v_5(\vt_A-\frac14)=0$.  Also $v_5(c_1)=v_5(4(\eta-1))=0$.  The Newton polygon of $F$ therefore begins with the segment from $(0,2)$ to $(1,0)$: exactly one root of $F$ has positive valuation, and its valuation is $2$.  This root is $\vt_B-\frac14$, so by~\eqref{eq:unitroots}
\[
v_5(\vt_B-b_1)=v_5(\psi(\vt_B))=2,\qquad v_5(\vt_A-b_1)=v_5(\psi(\vt_A))=0 .
\]

\emph{Step 6: the valuations of $\vt-b_i$ and $\psi(\vt)$.}  We show, for all $n\ge0$:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item $v_5(\vt_A-b_1)=0$, $v_5(\vt_A-b_2)=v_5(\vt_A-b_3)=-1$ and $v_5(\psi(\vt_A))=0$;
\item $v_5(\vt_B-b_1)=v_5(\psi(\vt_B))=n+2$, and $v_5(\vt_B-b_2)=v_5(\vt_B-b_3)=-1$;
\item $v_5(\vt_C-b_1)=-1$, $v_5(\psi(\vt_C))=n+4$, and $\{v_5(\vt_C-b_2),v_5(\vt_C-b_3)\}=\{n+\tfrac32,\tfrac32\}$.
\end{enumerate}
For $n=0$, (a) and the first part of (b) are Step 5.  For $n>0$: in (a), $v_5(\vt_A)=n/5>0$, so $\vt_A-b_1\equiv-b_1$ is a unit and $\psi(\vt_A)\equiv14$ is a unit.  In (b), put $s=\vt_B-b_1$.  By~\eqref{eq:v5theta}, $v_5(s)=v_5(\psi(\vt_B))=n+v_5(4\vt_B-1)$, where $4\vt_B-1=(4b_1-1)+4s$ and $v_5(4b_1-1)=2$.  If $v_5(s)<2$ then $v_5(4\vt_B-1)=v_5(s)$ and $n=0$.  If $v_5(s)=2$ then $v_5(4\vt_B-1)\ge2$ and $v_5(s)\ge n+2>2$.  Both are impossible, so $v_5(s)>2$, $v_5(4\vt_B-1)=2$ and $v_5(s)=n+2$.  The remaining statements in (a) and (b) hold because $\vt_A,\vt_B$ are integral and $v_5(b_2)=v_5(b_3)=-1$.  In (c), for all $n\ge0$: $v_5(\vt_C)=-1$ gives $v_5(4\vt_C-1)=-1$ and $v_5(\vt_C-b_1)=-1$, so by~\eqref{eq:v5theta} $v_5(\psi(\vt_C))=n-1+5=n+4$ and
\[
v_5(\vt_C-b_2)+v_5(\vt_C-b_3)=n+4-2+1=n+3 .
\]
Since $v_5(b_2-b_3)=\frac32$ (\cref{lem:psi5}), if one of the two valuations exceeds $\frac32$ the other equals $\frac32$.  If neither does, their sum is at most $3$.  For $n>0$ this gives $\{n+\frac32,\frac32\}$.  For $n=0$ the sum is $3$ and both equal $\frac32$.

\emph{Step 7: the primes of $\Lt$ above $5$.}  As in the proof of \cref{lem:labels}, each prime $\PT$ of $\Lt$ above $5$ corresponds to a factor of $\Lop{\pe}\otimes(\Qp5\times\Qp5(b_2))$ for $\pe\in\{\pe_A,\pe_B,\pe_C\}$, and in $\Ltp{\PT}$ the elements $\vt$ and $b$ map to $\vt_\pe$ and to $b_1$ (in the factor $\Lop{\pe}\otimes\Qp5$) or to $b_2$ or $b_3$ (in the other).  By \cref{lem:labels}, $\Lop{\pe_C}\isom\Qp5(b_2)$, so $\Lop{\pe_C}\otimes\Qp5(b_2)$ is a product of two copies of $\Lop{\pe_C}$, in which $b$ maps to $b_2$ and to $b_3$ respectively.  All three primes above $\pe_C$ have $e(\PT/5)=2$.  Using $v_\PT(E)=e(\PT/5)\big(v_5(80000)+v_5(\vt_\pe-b_i)+3v_5(\psi(\vt_\pe))\big)$, where $b_i$ is the image of $b$ in $\Ltp{\PT}$, with $v_5(80000)=4$, Step 6 gives:
\begin{itemize}[leftmargin=2em]
\item above $\pe_B$: at $(1,1,1)$, $b\mapsto b_1$ and $v_\PT(E)=4+(n+2)+3(n+2)=4n+12$; at $(2,1,1)$, $b\mapsto b_2$ and $v_\PT(E)=2\,(4-1+3(n+2))=6n+18$;
\item above $\pe_A$: at $(5,1,5)$, $b\mapsto b_1$ and $v_\PT(E)=5\cdot4=20$; at $(10,1,5)$, $b\mapsto b_2$ and $v_\PT(E)=10\,(4-1)=30$;
\item above $\pe_C$: with $b\mapsto b_1$, $v_\PT(E)=2\,(4-1+3(n+4))=6n+30$; with $b$ mapped to a root $b_i\in\{b_2,b_3\}$ with $v_5(\vt_C-b_i)=n+\frac32$, $v_\PT(E)=2\,(4+n+\frac32+3(n+4))=8n+35$; with $b$ mapped to the other one, $v_\PT(E)=2\,(4+\frac32+3(n+4))=6n+35$.
\end{itemize}
Since $n=5v_5(X)\equiv0\pmod5$, the residues modulo $5$ are as stated.
\end{proof}

\begin{remark}
The labels do not distinguish the three primes with label $(2,1,2)$, and the proof does not determine which of them carries which of the values $6n+30$, $8n+35$, $6n+35$.  All three values are $\equiv0\pmod5$, so condition (V) is the same for every assignment.  Condition (V) concerns only the primes above $5$: the valuations of $E$ at the primes above $7$ are left free.
\end{remark}

\section{Auxiliary primes}\label{sec:aux}

Here we derive the condition (Q) of \cref{sec:sieve}.  For sixteen primes $q\equiv1\pmod5$, the splitting of $\Lo$ at $q$ shows that $q\nmid XYZ$ (\cref{cor:aux}).  At such a prime the residue of $\vt$ at each prime of $\Lo$ above $q$ is a root of $f_{\bar\eta}$, where $\bar\eta=\eta\bmod q$.  So the vector of fifth-power residue symbols of $E$ at the primes of $\Lt$ above $q$ lies in a finite set $\Iq$, which can be computed without knowing the solution (\cref{prop:A2}).

Throughout this section $q$ is a prime, $q\notin\{2,5,7\}$.  Then $q$ is unramified in $\Lo$ and in $\Lt$ (\cref{lem:fields}).  For a prime $\qq$ of $\Lo$ or $\qQ$ of $\Lt$ above $q$ we write $k(\qq)$, $k(\qQ)$ for the residue fields and $f(\qq)=[k(\qq):\Fq q]$.

\subsection{Definitions}

The \emph{type} of a nonzero polynomial over $\Fq q$ is the multiset of the degrees of its irreducible factors, counted with multiplicity.  The \emph{type of $\Lo$ at $q$} is the multiset $\{f(\qq):\qq\mid q\}$.  The \emph{type} of an unramified \'etale $\Qp q$-algebra is the multiset of residue degrees of its factor fields.  It is the multiset of orbit sizes of Frobenius on the roots of any defining polynomial.  If a defining polynomial has coefficients in $\Zp q$, a unit leading coefficient and a separable reduction modulo $q$, this multiset is the type of that reduction.

For $q\equiv1\pmod5$ let $\zeta_q\in\Fq q$ be the $((q-1)/5)$-th power of the least positive primitive root modulo $q$.  It is a primitive fifth root of unity in $\Fq q$.  For a prime $\qQ$ of $\Lt$ above $q$ and a $\qQ$-unit $\alpha$, the \emph{fifth-power residue symbol} $\sym_\qQ(\alpha)\in\F_5$ is defined by
\begin{equation}\label{eq:symbol}
\alpha^{(\#k(\qQ)-1)/5}\equiv\zeta_q^{\,\sym_\qQ(\alpha)}\pmod\qQ .
\end{equation}
It is a homomorphism from the $\qQ$-units to $\F_5$ that vanishes on fifth powers.  We use the same notation for an element $\bar\alpha\in k(\qQ)^\times$.  For a prime $\qq$ of $\Lo$ above $q$ the symbol $\sym_\qq$ is defined in the same way, with $k(\qq)$ in place of $k(\qQ)$.

\begin{definition}\label{def:Iq}
Let $q\equiv1\pmod5$.  Call $\bar\eta\in\Fq q\smallsetminus\{0,1\}$ \emph{admissible} if the type of $f_{\bar\eta}(t)=4t^5\psi(t)-\bar\eta(4t-1)\in\Fq q[t]$ is the type of $\Lo$ at $q$.  For admissible $\bar\eta$, an \emph{admissible family} is a choice, for each prime $\qq$ of $\Lo$ above $q$, of a root $t_\qq\in k(\qq)$ of $f_{\bar\eta}$ whose minimal polynomial over $\Fq q$ has degree $f(\qq)$, such that these minimal polynomials are pairwise distinct.  Let $\Iq\subseteq\F_5^m$, where $m$ is the number of primes $\qQ_1,\dots,\qQ_m$ of $\Lt$ above $q$, be the set of the vectors
\[
\Big(\sym_{\qQ_k}\big(80000\,(t_{\qq_k}-\bar b)\,\psi(t_{\qq_k})^3\big)\Big)_{k=1}^{m},\qquad \qq_k=\qQ_k\cap\Lo,
\]
over all admissible $\bar\eta$ and all admissible families.  Here $\bar b$ is the residue of $b$ modulo $\qQ_k$, and $t_{\qq_k}$ is viewed in $k(\qQ_k)$ through the inclusion $k(\qq_k)\subseteq k(\qQ_k)$ induced by $\Lo\subseteq\Lt$.
\end{definition}

The arguments of the symbols are nonzero: if $t$ is a root of $f_{\bar\eta}$ with $\bar\eta\ne0$ and $\psi(t)=0$ then $\bar\eta(4t-1)=0$, so $t=\frac14$.  But $\psi(\frac14)=5^2\cdot7^2/2^6\ne0$ in $\Fq q$.  So $\psi(t)\ne0$, and in particular $t\ne\bar b$.

\subsection{The local algebras when \texorpdfstring{$q$}{q} divides \texorpdfstring{$XYZ$}{XYZ}}

The next proposition is a version of~\cite[Proposition~4.11 and Table~4.12]{Putz}, proved here in the form used below.

\begin{proposition}\label{prop:A1}
Let $(X,Y,Z)$ be a solution and $q\notin\{2,5,7\}$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item If $q\mid X$, then $\Aeta\otimes\Qp q$ is unramified and its type is $\type(\psi\bmod q)\cup\type(s^5-c)$ for some $c\in\Fq q^\times$.
\item If $q\mid Z$, then $\Aeta\otimes\Qp q$ is unramified and its type is $\{1\}\cup\type(s^7-c)$ for some $c\in\Fq q^\times$.
\item Let $\Psi_i$ run over the irreducible factors of $\Psi\bmod q$, let $d_i=\deg\Psi_i$, and let $r_i\in\Fq{q^{d_i}}$ be a root of $\Psi_i$.  If $q\mid Y$, then $\Aeta\otimes\Qp q$ is unramified, and there is $\alpha\in\Fq q^\times$ such that its type is the union of the $T_i$, where $T_i=\{d_i,d_i\}$ if $\alpha(4r_i-1)$ is a square in $\Fq{q^{d_i}}$ and $T_i=\{2d_i\}$ otherwise.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Here $q\nmid Z$ and $v_q(\eta)=5k$ with $k=v_q(X)\ge1$.  Write $\eta=q^{5k}\eta_0$ with $\eta_0\in\Zp q^\times$.  The coefficients of $\feta$ have valuations $0$ at $t^8,t^7,t^6,t^5$ and $5k$ at $t^1,t^0$, so the Newton polygon has vertices $(0,5k)$, $(5,0)$, $(8,0)$, and $\feta=GH$ over $\Qp q$, where $G$ has the five roots of valuation $k$ and $H$ the three unit roots.  Since $\feta\equiv4t^5\psi(t)\pmod q$ and $\psi(0)\ne0$, the unit roots reduce to the roots of $\psi\bmod q$, which is separable of degree $3$ ($\disc\psi=-2^2\cdot5^7\cdot7$, leading coefficient $25$).  So $\Qp q[t]/(H)$ is unramified of type $\type(\psi\bmod q)$.  For $G$, the polynomial $F(s)=q^{-5k}\feta(q^ks)=4s^5\psi(q^ks)-\eta_0(4q^ks-1)$ has integral coefficients and $F\equiv56s^5+\eta_0\pmod q$, which is separable of degree $5$.  So $F$ has five integral roots, distinct modulo $q$; they are the roots of $G$ divided by $q^k$.  Hence $\Qp q[t]/(G)$ is unramified of type $\type(s^5-c)$ with $c=-\eta_0/56\bmod q$.

(b) Here $q\nmid X$ and $v_q(\eta)=-7k$ with $k=v_q(Z)\ge1$.  Write $\eta=q^{-7k}\eta_1$ with $\eta_1\in\Zp q^\times$.  Then
\begin{multline*}
\Phi(t)=q^{8k}\feta(q^{-k}t)=100t^8+80q^kt^7+56q^{2k}t^6+56q^{3k}t^5-4\eta_1t+\eta_1q^k\\
\equiv4t\,(25t^7-\eta_1)\pmod q,
\end{multline*}
which is separable.  As $\Qp q[t]/(\feta)\isom\Qp q[t]/(\Phi)$, the algebra is unramified of type $\{1\}\cup\type(s^7-c)$ with $c=\eta_1/25\bmod q$.

(c) Here $v_q(\eta-1)=v_q(-Y^2/Z^7)=2k$ with $k=v_q(Y)\ge1$.  Write $\eta-1=q^{2k}\alpha$ with $\alpha\in\Zp q^\times$.  By~\eqref{eq:belyi}, $\feta=\Psi^2-q^{2k}\alpha(4t-1)$.  The polynomial $\Psi\bmod q$ is separable of degree $4$ ($\disc\Psi=-2^6\cdot5^2\cdot7^3$, leading coefficient $10$), and $\Psi(\frac14)=-35/128\ne0$.  Let $\tilde r$ be a root of $\Psi$ in the maximal unramified extension $W$ of $\Qp q$, with reduction $r$.  In $F_r(s)=q^{-2k}\feta(\tilde r+q^ks)$ the coefficient of $s^j$ is $q^{(j-2)k}\feta^{(j)}(\tilde r)/j!$: it is $-\alpha(4\tilde r-1)$ for $j=0$, $-4\alpha q^k$ for $j=1$, $\Psi'(\tilde r)^2$ for $j=2$, and divisible by $q$ for $j\ge3$.  So $F_r\equiv\Psi'(r)^2s^2-\alpha(4r-1)\pmod q$, a separable quadratic.  Its two roots lift to roots $s\in W$, and the eight numbers $\tilde r+q^ks$ (four $\tilde r$, two $s$ each) are distinct roots of $\feta$, hence all of them.  So the algebra is unramified, and Frobenius permutes the pairs $(r,\bar s)$, where $\bar s$ is the reduction of $s$.  If $r$ is a root of the irreducible factor $\Psi_i$ of $\Psi\bmod q$, the orbit of $(r,\bar s)$ has size $d_i$ if $\bar s\in\Fq{q^{d_i}}$, that is, if $\alpha(4r-1)/\Psi'(r)^2$, equivalently $\alpha(4r-1)$, is a square in $\Fq{q^{d_i}}$, and size $2d_i$ otherwise.
\end{proof}

\subsection{Primes not dividing \texorpdfstring{$XYZ$}{XYZ}}

\begin{proposition}\label{prop:A2}
Let $(X,Y,Z)$ be a solution with $\Aeta\isom\Lo$, and let $\vt$ and $E$ be as in \cref{sec:descent}.  Let $q\notin\{2,5,7\}$ with $q\nmid XYZ$, and $\bar\eta=\eta\bmod q$.  Then $\bar\eta\notin\{0,1\}$, the polynomial $f_{\bar\eta}$ is separable of degree $8$ and its type is the type of $\Lo$ at $q$.  For each prime $\qq$ of $\Lo$ above $q$, $\vt$ is $\qq$-integral, its residue $\bar\vt_\qq\in k(\qq)$ is a root of $f_{\bar\eta}$ with minimal polynomial of degree $f(\qq)$, and these minimal polynomials are pairwise distinct.  The element $E$ is a unit at every prime $\qQ$ of $\Lt$ above $q$, with
\[
E\equiv80000\,(\bar\vt_\qq-\bar b)\,\psi(\bar\vt_\qq)^3\pmod\qQ,\qquad\qq=\qQ\cap\Lo .
\]
Consequently, if also $q\equiv1\pmod5$, then $\big(\sym_\qQ(E)\big)_{\qQ\mid q}\in\Iq$.
\end{proposition}

\begin{proof}
Since $q\nmid XYZ$ and $1-\eta=Y^2/Z^7$, $\eta$ is $q$-integral with $\bar\eta\ne0,1$.  By \cref{lem:disc}, $f_{\bar\eta}$ is separable (its leading coefficient $100$ is a unit).  Then $\feta/100\in\Zp q[t]$ is monic with unit discriminant, so $\Zp q[t]/(\feta)$ is \'etale over $\Zp q$ and is the maximal order of $\Qp q[t]/(\feta)\isom\Lo\otimes\Qp q$ ($t\mapsto\vt$).  Hence $\vt$ is integral at every $\qq\mid q$, and reduction gives an isomorphism $\Fq q[t]/(f_{\bar\eta})\isom\prod_{\qq\mid q}k(\qq)$, $t\mapsto(\bar\vt_\qq)$.  The left side is a product of fields, one for each irreducible factor of $f_{\bar\eta}$.  An isomorphism between finite products of fields matches the factors bijectively.  So each $\bar\vt_\qq$ is a root of exactly one irreducible factor of $f_{\bar\eta}$, which is its minimal polynomial and has degree $f(\qq)$, and different primes $\qq$ give different factors.  In particular the type of $f_{\bar\eta}$ is the type of $\Lo$ at $q$.  By \cref{prop:D1}(iii), $E$ is a unit at every $\qQ\mid q$, and since the reductions of $\Lo$ and $\Lt$ are compatible with $k(\qq)\subseteq k(\qQ)$, $E$ reduces to $80000(\bar\vt_\qq-\bar b)\psi(\bar\vt_\qq)^3$.  So $\bar\eta$ is admissible and $(\bar\vt_\qq)_\qq$ is an admissible family, which gives the last assertion.
\end{proof}

\subsection{The auxiliary primes}

We searched the primes $q\equiv1\pmod5$ up to $700$ for primes at which the splitting of $\Lo$ excludes $q\mid XYZ$.  Sixteen of them qualify, more than the sieve of \cref{sec:sieve} needs.

\begin{proposition}\label{prop:A3}
Among the primes $q\equiv1\pmod5$ with $11\le q\le700$, the type of $\Lo$ at $q$ is not of any of the forms \textup{(a)}, \textup{(b)}, \textup{(c)} of \cref{prop:A1} \textup{(}for any $c$, $\alpha$\textup{)} exactly for the sixteen primes
\[
q\in\cQ=\{11,101,131,181,211,251,271,311,331,401,431,461,541,601,631,661\}.
\]
For these primes the types, the numbers of admissible residues $\bar\eta$, the numbers $m$ of primes of $\Lt$ above $q$, and the sizes of the sets $\Iq$ are those of \cref{tab:aux}; the sets $\Iq$ are listed in \cref{app:Iq}.
\end{proposition}

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}rlrrr@{\qquad}rlrrr@{}}
\toprule
$q$ & type of $\Lo$ & $\#\bar\eta$ & $m$ & $\#\Iq$ & $q$ & type of $\Lo$ & $\#\bar\eta$ & $m$ & $\#\Iq$\\
\midrule
11 & 1,1,2,4 & 1 & 4 & 1 & 331 & 4,4 & 23 & 6 & 21\\
101 & 2,3,3 & 5 & 7 & 16 & 401 & 1,7 & 102 & 2 & 1\\
131 & 2,2,4 & 9 & 9 & 112 & 431 & 1,7 & 144 & 2 & 1\\
181 & 1,1,1,2,3 & 9 & 11 & 59 & 461 & 1,3,4 & 70 & 7 & 84\\
211 & 2,6 & 37 & 4 & 24 & 541 & 1,7 & 162 & 2 & 1\\
251 & 2,2,4 & 16 & 9 & 172 & 601 & 1,1,6 & 105 & 7 & 120\\
271 & 8 & 71 & 3 & 5 & 631 & 1,2,2,3 & 56 & 6 & 25\\
311 & 1,1,1,1,4 & 6 & 11 & 240 & 661 & 2,3,3 & 28 & 7 & 68\\
\bottomrule
\end{tabular}
\vspace{3pt}
\caption{The sixteen auxiliary primes: the type of $\Lo$ at $q$, the number of admissible residues $\bar\eta\in\Fq q$, the number $m$ of primes of $\Lt$ above $q$, and the size of $\Iq$.}\label{tab:aux}
\end{table}

\begin{proof}
A finite computation (\cref{app:computations}): for each prime $q\equiv1\pmod5$ up to $700$, list all the types of the forms (a), (b), (c) over all $c,\alpha\in\Fq q^\times$ and compare with the type of $\Lo$ at $q$.  For $q\in\cQ$, enumerate the admissible $\bar\eta$ and families and compute the symbols.  The type of $\Lo$ at $q$ is read off from the prime decomposition of $q$ in $\Lo$.  For $q\in\cQ$ the prime $q$ does not divide the index $2^7\cdot5\cdot41$ of $\Z[a]$, so by the Dedekind--Kummer theorem it is also the type of $h\bmod q$.  For $q=41$, which divides the index, the type of $\Lo$ at $q$ is $\{1,2,5\}$, which is of the form (a).
\end{proof}

\needspace{4\baselineskip}
\begin{corollary}\label{cor:aux}
Let $(X,Y,Z)$ be a solution with $\Aeta\isom\Lo$.  For every $q\in\cQ$ we have $q\nmid XYZ$ and $\big(\sym_\qQ(E)\big)_{\qQ\mid q}\in\Iq$.
\end{corollary}

\begin{proof}
If $q\mid XYZ$, then by \cref{prop:A1} the type of $\Aeta\isom\Lo$ at $q$ would be of one of the forms (a), (b), (c), which \cref{prop:A3} excludes.  So $q\nmid XYZ$, and \cref{prop:A2} applies.
\end{proof}

\needspace{4\baselineskip}
\begin{remark}
The single admissible residue at $q=11$ is $\bar\eta=7$, in agreement with~\cite[Theorem~4.34(v)]{Putz}.
\end{remark}

\section{The group \texorpdfstring{$\Sel$}{L24(S,5)}}\label{sec:selmer}

The sieve of \cref{sec:sieve} is carried out in coordinates on $\Sel$.  Since the class number of $\Lt$ is $1$, $\Sel$ is the group of $S$-units of $\Lt$ modulo fifth powers, with an explicit basis (\cref{prop:basis}).  The norm from $\Lt$ to $\Lo$ is given by an explicit matrix (\cref{lem:normdata}).

\subsection{The class number of \texorpdfstring{$\Lt$}{L24}}

\begin{theorem}\label{thm:classnumber}
The class number of $\Lt$ is $1$.
\end{theorem}

\Cref{app:classnumber} proves it without assuming the generalized Riemann hypothesis.  The descent uses only the consequence that $5$ does not divide the class number of $\Lt$, through \cref{prop:basis}(ii) below, and nothing about the class group of $\Lo$.

\subsection{A basis}

Let $\OS$ be the ring of $S$-integers of $\Lt$.  If $\alpha\in\Lt^\times$ represents a class in $\Sel$, then $\alpha\,\OS=\mathfrak a^5$ for a fractional ideal $\mathfrak a$ of $\OS$, and the class of $\mathfrak a$ in the class group $\Cl(\OS)$ depends only on the class of $\alpha$.  This gives an exact sequence
\begin{equation}\label{eq:exact}
0\longrightarrow\OS^\times/\OS^{\times5}\longrightarrow\Sel\longrightarrow\Cl(\OS)[5]\longrightarrow0,
\end{equation}
where the first map is injective because an $S$-unit that is a fifth power in $\Lt$ is the fifth power of an $S$-unit, and the kernel of the second consists of the classes of $S$-units: if $\mathfrak a=w\OS$ then $\alpha w^{-5}\in\OS^\times$.  The second map is surjective: if $\mathfrak a^5=\alpha\OS$, then the class of $\alpha$ lies in $\Sel$ and maps to that of $\mathfrak a$.  The group $\Cl(\OS)$ is a quotient of the class group of $\Lt$.  By Dirichlet's $S$-unit theorem, $\OS^\times\isom\mu(\Lt)\times\Z^{r}$ with $r=r_1+r_2-1+\#S=2+11-1+12=24$, and $\mu(\Lt)=\{\pm1\}$ because $\Lt$ has a real embedding.  So $\OS^\times/\OS^{\times5}\isom\F_5^{24}$.

The elements $B_1,\dots,B_{24}$ of $\Lt$ are listed in \cref{tab:B}, as polynomials in $a$ and $b$.  For $i\le12$, $B_i$ generates the prime $\PT_i$ of \cref{tab:Sprimes}, and $B_{13},\dots,B_{24}$ are units.

\begin{proposition}\label{prop:basis}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item The elements $B_1,\dots,B_{24}$ are $S$-units, $v_{\PT_i}(B_j)=1$ if $i=j\le12$ and $v_{\PT_i}(B_j)=0$ otherwise, and their classes in $\Lt^\times/\Lt^{\times5}$ are linearly independent over $\F_5$.
\item  The  classes of $B_1,\dots,B_{24}$ form a basis of $\Sel\isom\F_5^{24}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Each $B_j$ has a characteristic polynomial over $\Q$ whose coefficients have denominators divisible only by $2$, $5$ and $7$, and its norm $\Norm{\Lt/\Q}{B_j}$ is $-2$ ($j=1$), $5$ ($2\le j\le8$), $-7$ ($9\le j\le12$) or $1$ ($j\ge13$).  So $B_j$ is integral at every prime of $\Lt$ outside $S$, and its norm is prime to every rational prime other than $2$, $5$, $7$.  Hence $B_j$ is an $S$-unit.  The valuations are computed with \texttt{nfeltval}.  For independence, let $\qQ$ run over the $97$ primes of $\Lt$ above the sixteen primes of $\cQ$.  The $97\times24$ matrix $\big(\sym_{\qQ}(B_j)\big)$ over $\F_5$ has rank $24$ (the rows for $q\in\{11,101,131,181\}$ already have rank $24$).  Each $\sym_{\qQ}$ is a homomorphism on the $\qQ$-units that vanishes on fifth powers.  If $\prod_jB_j^{c_j}=\gamma^5$ with $\gamma\in\Lt^\times$, then $\gamma$ is an $S$-unit, hence a unit at every such $\qQ$, and applying the symbols gives $\sum_jc_j\sym_{\qQ}(B_j)=0$ for all $\qQ$.  As the matrix has rank $24$, $c\equiv0\pmod5$.  These computations are listed in \cref{app:computations}.

(ii)  Since $\Cl(\OS)$ is a quotient of the class group of $\Lt$, which is trivial by \cref{thm:classnumber}, we have  $\Cl(\OS)[5]=0$ and~\eqref{eq:exact} gives $\Sel=\OS^\times/\OS^{\times5}\isom\F_5^{24}$, in which the $24$ independent classes of (i) form a basis.
\end{proof}

If the class of $\alpha\in\Lt^\times$ lies in $\Sel$, we write $c=(c_1,\dots,c_{24})\in\F_5^{24}$ for its coordinate vector on this basis.  Since the valuation matrix $\big(v_{\PT_i}(B_j)\big)_{i\le12,\,j\le24}$ is $(I_{12}\mid0)$ by \cref{prop:basis}(i), $c_i\equiv v_{\PT_i}(\alpha)\pmod5$ for $i\le12$.

\subsection{The norm map}\label{sec:normdata}

Let $u_1,\dots,u_{10}\in\Lo$ be the elements of \cref{tab:u}: $u_1,\dots,u_6$ generate the primes of $\Lo$ above $2$, $5$, $7$ (the valuation matrix is the identity), and $u_7,\dots,u_{10}$ are units.

\begin{lemma}\label{lem:normdata}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item The classes of $u_1,\dots,u_{10}$ in $\Lo^\times/\Lo^{\times5}$ are linearly independent over $\F_5$.
\item There are exact identities
\[
\Norm{\Lt/\Lo}{B_j}=\pm\prod_{i=1}^{10}u_i^{\NM_{ij}}\quad(1\le j\le24),\qquad 2=\pm\prod_{i=1}^{10}u_i^{\TT_i},
\]
with the integer matrix $\NM\in M_{10\times24}(\Z)$ and vector $\TT\in\Z^{10}$ printed in~\eqref{eq:NM}.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The fifth-power residue symbols of $u_1,\dots,u_{10}$ at the $47$ primes of $\Lo$ above the primes of $\cQ$ form a matrix of rank $10$ over $\F_5$.  Since the $u_i$ are units at these primes, the argument of \cref{prop:basis}(i) shows that their classes are independent.  This matrix can be recomputed from \cref{tab:u,tab:primesq}: the primes of $\Lo$ above $q$ are the ideals $(q,h_k(a))$ of \cref{tab:primesq}, with residue fields $\Fq q[x]/(h_k)$.

(ii) For an element $B(a,b)$ of $\Lt$ written as a polynomial in $a$ and $b$, $\Norm{\Lt/\Lo}{B}$ is the resultant $\operatorname{Res}_t\big(\psi(t)/25,\,B(a,t)\big)$, computed exactly in $\Q[a]/(h(a))$.  It equals the stated product up to sign, and the identity for $2$ is checked by computing the product $\prod_iu_i^{\TT_i}$ in the same ring.  See \cref{app:computations}.
\end{proof}

\section{The sieve, and the proof of \texorpdfstring{\cref{thm:L8}}{Theorem 1.1}}\label{sec:sieve}

We now write the conditions of \cref{sec:descent,sec:local,sec:aux} in the coordinates of \cref{sec:selmer}, show by a finite computation that no class satisfies all of them (\cref{thm:sieve}), and deduce \cref{thm:L8}.

For each $q\in\cQ$, number the primes of $\Lt$ above $q$ as $\qQ_1,\dots,\qQ_m$ in the order of \cref{app:primesq}, and let $\Mq\in M_{m\times24}(\F_5)$ be the matrix $\big(\sym_{\qQ_k}(B_j)\big)_{k,j}$, printed in \cref{app:Mq}.  The sets $\Iq\subseteq\F_5^m$ of \cref{def:Iq}, with coordinates in the same order, are printed in \cref{app:Iq}.

\begin{theorem}\label{thm:sieve}
There is no $c\in\F_5^{24}$ satisfying all of the following conditions:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item[\textup{(N)}] $\NM c\equiv\TT\pmod5$;
\item[\textup{(V)}] $c_3=2$, $c_5=3$ and $c_2=c_4=c_6=c_7=c_8=0$;
\item[\textup{(Q)}] $\Mq c\in\Iq$ for $q=181,311,131,251,101$.
\end{enumerate}
More precisely, the matrix $\NM$ has rank $10$ over $\F_5$, so \textup{(N)} defines an affine subspace of $\F_5^{24}$ of dimension $14$; adding \textup{(V)} gives an affine subspace $\mathcal A$ of dimension $10$, that is, $5^{10}=9\,765\,625$ vectors.  Imposing \textup{(Q)} for $q=181,311,131,251,101$ in turn leaves $36\,875$, $567$, $19$, $1$ and $0$ vectors.
\end{theorem}

\begin{proof}
Of the seven conditions in (V), only four are independent of (N).  Indeed, the rows of (N) for the three primes of $\Lo$ above $5$, generated by $u_2$, $u_3$ and $u_4$, say that the norm has valuation $0$ modulo $5$ there; since every prime of $\Lt$ above $5$ has residue degree $1$ over $\Lo$, these rows read $c_6+c_7\equiv0$, $c_3+c_5\equiv0$ and $c_2+c_4+c_8\equiv0$, and (V) satisfies them.  The affine space $\mathcal A$ is $\{c_0+\sum_{k=1}^{10}\lambda_kd_k:\lambda\in\F_5^{10}\}$ with $c_0$ and $d_1,\dots,d_{10}$ printed in~\eqref{eq:affine}.  All $5^{10}$ of its elements were listed and tested against (Q) by arithmetic modulo $5$ (\cref{app:computations}).  The $19$ vectors that satisfy (Q) for $q=181,311,131$ are printed in \cref{tab:survivors} together with their images under $M_{251}$.  Exactly one of these images lies in $I(251)$, and for that vector $c^\ast$,
\[
M_{101}\,c^\ast=(1,4,2,3,0,3,0)\notin I(101),
\]
by the list of $I(101)$ in \cref{app:Iq}.
\end{proof}

Each count is the number of classes of $\Sel$ satisfying the conditions imposed so far, so it does not depend on the basis $B_1,\dots,B_{24}$ or on the elements $u_i$.  The intermediate counts depend on the order in which the five primes are imposed, but the final count does not.  The five primes are those with the smallest proportion $\#\Iq/5^m$ (\cref{tab:aux}), taken in increasing order of that proportion.  A separately written program gives the same counts (\cref{app:independent}).

\begin{proof}[Proof of \cref{thm:L8}]
Suppose that $(X,Y,Z)$ is a solution with $\Aeta\isom\Lo$.  Let $\vt\in\Lo$ and $E$ be as in \cref{sec:descent}.
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item By \cref{prop:D1}, the class of $E$ lies in $\Sel$.  By \cref{prop:basis}(ii) it has a coordinate vector $c\in\F_5^{24}$: $E=\beta^5\prod_jB_j^{c_j}$ with $\beta\in\Lt^\times$ and integers $c_j$ (read modulo $5$).\looseness=-1
\item Condition (N).  By \cref{prop:D2}, $\Norm{\Lt/\Lo}{E}\in2\,\Lo^{\times5}$.  Taking norms in (1) and using \cref{lem:normdata}(ii), $\prod_iu_i^{(\NM c-\TT)_i}\in\pm\Lo^{\times5}=\Lo^{\times5}$, so $\NM c\equiv\TT\pmod5$ by \cref{lem:normdata}(i).
\item Condition (V).  For $\PT\in S$ we have $v_\PT(E)=5v_\PT(\beta)+\sum_jc_jv_\PT(B_j)$, so $c_i\equiv v_{\PT_i}(E)\pmod5$ for $i\le12$.  By \cref{prop:five} and \cref{tab:Sprimes}, $v_{\PT_3}(E)\equiv2$, $v_{\PT_5}(E)\equiv3$ and $v_{\PT_i}(E)\equiv0$ for $i\in\{2,4,6,7,8\}$.
\item Condition (Q).  Let $q\in\cQ$.  By \cref{cor:aux}, $q\nmid XYZ$ and $\big(\sym_{\qQ_k}(E)\big)_k\in\Iq$.  By \cref{prop:D1}(iii) and since the $B_j$ are $S$-units, $E$ and the $B_j$ are units at every $\qQ_k$, hence so is $\beta$, and $\sym_{\qQ_k}(E)=\sum_jc_j\sym_{\qQ_k}(B_j)$.  So $\Mq c\in\Iq$.
\end{enumerate}
This contradicts \cref{thm:sieve}.
\end{proof}

\needspace{4\baselineskip}
\begin{remark}\label{rem:robust}
The following computations lie outside the proof.  They show how much each condition contributes (\cref{app:computations}).
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item On the affine space defined by (N), the first coordinate, which is the valuation at $\PT_1$ modulo $5$, is identically $3$, in agreement with \cref{lem:two}.
\item With all sixteen primes of $\cQ$ imposed, no vector survives.  If any single prime of $\cQ$ is omitted, still none survives, except that $2$, $2$ and $1$ vectors survive when $131$, $181$ or $311$, respectively, is omitted.
\item For each of the five primes $q=181,311,131,251,101$, every vector of $\Iq$ is attained as $\Mq c$ with $c\in\mathcal A$, so no element of $\Iq$ is excluded by (N) and (V) alone.
\item If the values $2$ and $3$ that (V) prescribes at $\PT_3$ and $\PT_5$ are exchanged, again no vector survives, so the conclusion does not depend on telling these two primes apart.  Without condition (V), exactly $6$ vectors satisfy (N) and (Q) for all sixteen primes, and none of them satisfies (V).
\end{enumerate}
\end{remark}

\needspace{5\baselineskip}
\begin{remark}\label{rem:whyfive}
Five primes can be expected to suffice for the following reason.  Let $q\in\cQ$, let $\qq$ be a prime of $\Lo$ above $q$, and let $\alpha\in\Lt$ be a unit at every prime above $\qq$.  Since $\sym_\qQ(\alpha)=\sym_\qq\big(\Nm_{k(\qQ)/k(\qq)}\bar\alpha\big)$ for $\qQ\mid\qq$, and $q$ is unramified in $\Lt$,
\[
\sum_{\qQ\mid\qq}\sym_\qQ(\alpha)=\sym_\qq\big(\Norm{\Lt/\Lo}{\alpha}\big).
\]
On $\mathcal A$ the norm class is that of $2$, by (N).  So for $c\in\mathcal A$ the symbols of $\prod_jB_j^{c_j}$ above each prime $\qq$ add up to $\sym_\qq(2)$, and $c\mapsto\Mq c$ takes at most $5^{m-m'}$ values on $\mathcal A$, where $m'$ is the number of primes of $\Lo$ above $q$.  When $m'=m$, as for $q=11$, $401$, $431$ and $541$, it takes a single value, which lies in $\Iq$, so the condition at $q$ gives no information, although $\#\Iq=1$ there.  For the five primes of \cref{thm:sieve} it takes exactly $5^{m-m'}$ values, and by \cref{rem:robust}(c) every element of $\Iq$ is one of them.  The fractions of these values that lie in $\Iq$ are
\[
\frac{59}{5^6},\qquad \frac{240}{5^6},\qquad \frac{112}{5^6},\qquad \frac{172}{5^6},\qquad \frac{16}{5^4}
\]
for $q=181$, $311$, $131$, $251$, $101$.  In particular the condition at $181$ keeps $59\cdot5^4=36\,875$ of the $5^{10}$ vectors of $\mathcal A$, as in \cref{thm:sieve}.  If the five conditions were independent, the expected number of surviving vectors would be $5^{10}\cdot59\cdot240\cdot112\cdot172\cdot16/5^{28}\approx0.001$.
\end{remark}

\section{A test on fibres where the descent element exists}\label{sec:control}

A sieve that ends with no survivors could in principle do so because a condition was implemented wrongly.  To test the implementation, we applied the same programs to fibres of $\varphi$ above rational points of a twisted equation, where the element $E$ is defined and its class must survive every condition.  \Cref{prop:D1,prop:D2} use only coprime nonzero integers $X$, $Z$ and a root $\vt$ of $\feta$, not a solution of~\eqref{eq:main}, so they apply to such fibres (for \cref{prop:D2} because $\psi$ is irreducible over any field of degree $8$, as in \cref{lem:fields}(c)).  We use the twisted equation
\[
X^5+2Y^2=Z^7,
\]
because the fibres above its points with $X$, $Z$ coprime and $Y\ne0$ are, like $\Lo$, unramified outside $2$, $5$ and $7$ (the arguments of \cref{prop:A1,prop:A2} apply).  It has the points $(X,Y,Z)=(-1,1,1)$ and $(-3,11,-1)$, which give $\eta=X^5/Z^7=-1$ and $\eta=243$.  For each of them, let $K_8=\Aeta$ and $K_{24}=K_8(b)$.

\begin{itemize}[leftmargin=2em]
\item In both cases $\feta$ is irreducible with Galois group $S_8$, and $K_8$ is an octic field of signature $(2,3)$ and discriminant $-2^{18}\cdot5^6\cdot7^7$, not isomorphic to $\Lo$.  The field $K_{24}$ has degree $24$, signature $(2,11)$ and discriminant $-2^{56}\cdot5^{20}\cdot7^{23}$, and eleven primes above $2$, $5$ and $7$: one above $2$, six above $5$ and four above $7$.  Its class number, computed assuming the generalized Riemann hypothesis, is $2$ for $\eta=-1$ and $1$ for $\eta=243$.  Let $S$ now be the set of these eleven primes.  In both cases the class number is prime to $5$, so, under the same hypothesis, $K_{24}(S,5)$ has dimension $23$, the rank of the $S$-units of $K_{24}$.  These class numbers are used only in this test.
\item Let $\vt\in K_8$ be the class of $t$ and $E=80000(\vt-b)\psi(\vt)^3\in K_{24}$.  Its valuations at the primes outside $S$ are divisible by $5$: for $\eta=-1$ it is an $S$-unit, and for $\eta=243$ (where $3\mid X$) it has three prime factors above $3$, with exponents $20$, $15$ and $15$.  Its coordinate vector $c_E$ on a basis of $K_{24}(S,5)$ satisfies the norm condition, formed as (N) is in \cref{sec:sieve} but with this basis and with $S$-units of $K_8$.
\item At the six primes of $K_{24}$ above $5$, the valuations of $E$ modulo $5$ are $2$ at the prime with label $(1,1,1)$, $3$ at the prime with label $(2,1,1)$ and $0$ at the other four, and its valuation at the prime above $2$ is $\equiv3$: the values that \cref{lem:two,prop:five} give in the case $5\nmid XYZ$.  We impose these valuations at the primes above $5$ in place of (V).  Together with the norm condition they define an affine subspace of dimension $10$.
\item For the first twelve primes $q\equiv1\pmod5$ not dividing $XYZ$, the set $I_{K_8}(q)$, defined as in \cref{def:Iq} with $K_8$ in place of $\Lo$, contains the vector of residue symbols of $E$, and this vector equals $M_qc_E$, where $M_q$ now denotes the matrix of residue symbols of the basis of $K_{24}(S,5)$.
\item The sieve with the norm condition, these valuations and the twelve primes leaves exactly one of the $5^{10}$ classes of this affine subspace, and it is $c_E$.  With the primes taken in increasing order of $\#I_{K_8}(q)/5^m$, as in \cref{sec:sieve}, one class remains after five primes for $\eta=-1$ (the counts are $350$, $31$, $3$, $2$, $1$) and after six primes for $\eta=243$ (the counts are $30\,000$, $30\,000$, $514$, $40$, $9$, $1$).
\end{itemize}

\appendix
\crefalias{section}{appendix}\crefalias{subsection}{appendix}
\section{The data of the sieve}\label{app:data}

This appendix prints the data of the sieve: the basis of $\Sel$, the elements $u_i$ and the norm matrix, the primes of $\Lt$ above the auxiliary primes, the symbol matrices $\Mq$, the sets $\Iq$, the affine space $\mathcal A$ of \cref{thm:sieve} and the last stages of the sieve.  The same data, in machine-readable form, are part of the deposited programs and data~\cite{Companion257}, and the tables below are generated from them.  Throughout, $a$ is a root of $h$ and $b$ a root of $\psi$, as in \cref{sec:fields}.

\subsection{The basis of \texorpdfstring{$\Sel$}{L24(S,5)}}\label{app:B}

\Cref{tab:B} lists $B_1,\dots,B_{24}$.  Any other elements with the same classes modulo $\Lt^{\times5}$ would serve equally well.  All $B_j$ are algebraic integers, since their valuations are nonnegative at every prime.  The denominators $D_j$ appear because the ring of integers of $\Lt$ is not contained in $\Z[a,b]$ ($41$ divides the index of $\Z[a]$ in the ring of integers of $\Lo$, and $\Lo$ and $\Q(b)$ are both ramified at $2$, $5$ and $7$).

\begingroup\footnotesize\setlength{\tabcolsep}{3pt}\setlength{\abovetopsep}{4pt}
\begin{longtable}{@{}r r c >{\raggedright\arraybackslash}p{0.80\textwidth}@{}}
\caption{The basis $B_1,\dots,B_{24}$ of $\Sel$: $B_j=D_j^{-1}\sum_{k=0}^{2}\sum_{i=0}^{7}n_{j,k,i}\,a^ib^k$, with the coefficient vectors $(n_{j,k,0},\dots,n_{j,k,7})$ listed for $k=0,1,2$.  For $j\le12$, $B_j\mathcal O_{\Lt}=\PT_j$ (\cref{tab:Sprimes}); $B_{13},\dots,B_{24}$ are units.}\label{tab:B}\\
\toprule $j$ & $D_j$ & $k$ & $(n_{j,k,0},\dots,n_{j,k,7})$\\\midrule\endfirsthead
\toprule $j$ & $D_j$ & $k$ & $(n_{j,k,0},\dots,n_{j,k,7})$\\\midrule\endhead
\bottomrule\endfoot
$1$ & $57400$ & $0$ & ($616000$, $2248260$, $891800$, $-1045688$, $-793184$, $-129318$, $19824$, $5096$)\\
 &  & $1$ & ($547500$, $-315440$, $-816200$, $-218468$, $70426$, $25772$, $-1356$, $-564$)\\
 &  & $2$ & ($-4185000$, $-2994100$, $1328250$, $1522730$, $283140$, $-45170$, $-11215$, $415$)\\
\addlinespace[2pt]
$2$ & $57400$ & $0$ & ($-9240840$, $74060$, $8339100$, $1141420$, $-2039352$, $-586194$, $41202$, $18214$)\\
 &  & $1$ & ($22069160$, $-2441640$, $-18373100$, $-1773180$, $4462728$, $1205316$, $-92178$, $-37796$)\\
 &  & $2$ & ($36027400$, $-2682100$, $-30642750$, $-3512700$, $7422420$, $2093490$, $-149295$, $-65690$)\\
\addlinespace[2pt]
$3$ & $57400$ & $0$ & ($1140160$, $386680$, $-1017520$, $-456624$, $233212$, $136276$, $616$, $-4732$)\\
 &  & $1$ & ($2379260$, $205380$, $-2220620$, $-502664$, $559582$, $201446$, $-9734$, $-6312$)\\
 &  & $2$ & ($6561400$, $228200$, $-5753050$, $-1138210$, $1398480$, $478940$, $-21635$, $-15555$)\\
\addlinespace[2pt]
$4$ & $28700$ & $0$ & ($23989086072840$, $30139833484950$, $990502126600$, $-13649681055976$, $-6676750244206$, $-713037035417$, $181683706414$, $34086470894$)\\
 &  & $1$ & ($9523819929090$, $13514680552400$, $3428310034850$, $-3221358499136$, $-1987091283791$, $-247661314582$, $50989168649$, $10401811379$)\\
 &  & $2$ & ($-19950643879900$, $-23312801675250$, $2611366226500$, $13839146593710$, $6303844887010$, $633088295145$, $-175025073765$, $-31891577190$)\\
\addlinespace[2pt]
$5$ & $28700$ & $0$ & ($-985991160$, $-1214681790$, $45500$, $586244540$, $280715946$, $29402093$, $-7682248$, $-1426950$)\\
 &  & $1$ & ($-987651460$, $-1269154590$, $-98832550$, $518104290$, $261059956$, $28510293$, $-7045973$, $-1336395$)\\
 &  & $2$ & ($138646850$, $120698650$, $-105762000$, $-164166900$, $-65775785$, $-5836355$, $1900530$, $329450$)\\
\addlinespace[2pt]
$6$ & $57400$ & $0$ & ($-3409000$, $866180$, $3970960$, $-94976$, $-1306928$, $-153398$, $65884$, $-728$)\\
 &  & $1$ & ($-22996300$, $-3982520$, $20509460$, $5247264$, $-4916358$, $-1654828$, $92074$, $50142$)\\
 &  & $2$ & ($12363000$, $2897200$, $-14398100$, $-5760290$, $4181880$, $2306080$, $11860$, $-83745$)\\
\addlinespace[2pt]
$7$ & $57400$ & $0$ & ($768600$, $1877540$, $-56280$, $-1211448$, $-330120$, $71890$, $19068$, $-2716$)\\
 &  & $1$ & ($-1450000$, $-348260$, $1207520$, $329672$, $-200520$, $-77430$, $2268$, $2444$)\\
 &  & $2$ & ($-115000$, $2968600$, $826550$, $-1841420$, $-687800$, $92300$, $34895$, $-3840$)\\
\addlinespace[2pt]
$8$ & $57400$ & $0$ & ($77409080$, $-21088200$, $-54959380$, $-47376$, $12798408$, $2755340$, $-286874$, $-87668$)\\
 &  & $1$ & ($-594422120$, $19859600$, $522388420$, $69547264$, $-127339012$, $-37057640$, $2529766$, $1158932$)\\
 &  & $2$ & ($-774131800$, $49629000$, $663727550$, $79007210$, $-161013680$, $-45581100$, $3242865$, $1427105$)\\
\addlinespace[2pt]
$9$ & $57400$ & $0$ & ($-108290280$, $-116689020$, $12816300$, $58431212$, $24139640$, $2147194$, $-669410$, $-118398$)\\
 &  & $1$ & ($-145634980$, $-140864820$, $29101200$, $66358132$, $18644890$, $-327706$, $-588520$, $-40488$)\\
 &  & $2$ & ($-28757200$, $-9864800$, $18855500$, $566730$, $-10390400$, $-3287840$, $202700$, $111055$)\\
\addlinespace[2pt]
$10$ & $57400$ & $0$ & ($113032920$, $-10160640$, $-95216800$, $-10227644$, $23020088$, $6410796$, $-442456$, $-195678$)\\
 &  & $1$ & ($17117420$, $-8368840$, $-10121100$, $1822816$, $2312718$, $243396$, $-64106$, $-8998$)\\
 &  & $2$ & ($-125798700$, $3544900$, $110694750$, $14902740$, $-27007730$, $-7811310$, $577535$, $252530$)\\
\addlinespace[2pt]
$11$ & $57400$ & $0$ & ($7091450800$, $9293229960$, $1045060100$, $-3489201268$, $-1808229444$, $-201743192$, $48451410$, $9289574$)\\
 &  & $1$ & ($-9223554500$, $-10462728340$, $1824257600$, $6844205352$, $3048835666$, $299804258$, $-85204360$, $-15377006$)\\
 &  & $2$ & ($-19516815000$, $-23744790100$, $719652750$, $12213711280$, $5768619240$, $598529870$, $-158503025$, $-29331340$)\\
\addlinespace[2pt]
$12$ & $57400$ & $0$ & ($2634800$, $80220$, $-3025260$, $-583968$, $986580$, $344078$, $-17682$, $-11088$)\\
 &  & $1$ & ($-5200$, $1063820$, $905840$, $-259848$, $-401220$, $-81602$, $10108$, $2742$)\\
 &  & $2$ & ($7942000$, $3017300$, $-6039900$, $-2612970$, $1134200$, $563470$, $-12880$, $-16995$)\\
\addlinespace[2pt]
$13$ & $5$ & $0$ & ($-1$, $0$, $0$, $0$, $0$, $0$, $0$, $0$)\\
 &  & $1$ & ($9$, $0$, $0$, $0$, $0$, $0$, $0$, $0$)\\
 &  & $2$ & ($10$, $0$, $0$, $0$, $0$, $0$, $0$, $0$)\\
\addlinespace[2pt]
$14$ & $28700$ & $0$ & ($5349820$, $-284270$, $-4457390$, $-511644$, $1076124$, $300167$, $-21987$, $-9366$)\\
 &  & $1$ & ($4679370$, $-259570$, $-3891390$, $-476234$, $919389$, $258167$, $-18787$, $-8006$)\\
 &  & $2$ & ($5980550$, $-671050$, $-4929600$, $-393010$, $1234085$, $327005$, $-25680$, $-10340$)\\
\addlinespace[2pt]
$15$ & $28700$ & $0$ & ($-19068560$, $-14470260$, $5720470$, $8143184$, $2262386$, $-11984$, $-72835$, $-5950$)\\
 &  & $1$ & ($-8892210$, $-19736860$, $-7953330$, $7518324$, $6174471$, $1045676$, $-153485$, $-40175$)\\
 &  & $2$ & ($14361850$, $-3765400$, $-16321200$, $-1955640$, $4070065$, $1196390$, $-79900$, $-37750$)\\
\addlinespace[2pt]
$16$ & $57400$ & $0$ & ($45994480$, $-269640$, $-40799640$, $-6129536$, $9940084$, $3017840$, $-191828$, $-94528$)\\
 &  & $1$ & ($52616480$, $2206260$, $-47836240$, $-7983896$, $11513624$, $3585770$, $-218488$, $-111988$)\\
 &  & $2$ & ($-22420300$, $5286400$, $17270150$, $716060$, $-4329890$, $-1068700$, $93305$, $33930$)\\
\addlinespace[2pt]
$17$ & $57400$ & $0$ & ($2158520$, $-821100$, $-2342480$, $81088$, $547344$, $34370$, $-18144$, $-364$)\\
 &  & $1$ & ($-2326980$, $-1932100$, $1023820$, $1185368$, $194834$, $-35510$, $-7154$, $176$)\\
 &  & $2$ & ($7525300$, $1056000$, $-5388950$, $-1112980$, $774510$, $104100$, $-24185$, $-1110$)\\
\addlinespace[2pt]
$18$ & $57400$ & $0$ & ($-160876800$, $-30380000$, $153956180$, $44774156$, $-39381076$, $-15244124$, $648886$, $474194$)\\
 &  & $1$ & ($-234186200$, $-20546800$, $221268680$, $45660216$, $-56727736$, $-17659084$, $1154116$, $535054$)\\
 &  & $2$ & ($-57100500$, $15280500$, $51725200$, $-5732510$, $-13395290$, $-371510$, $466740$, $-4565$)\\
\addlinespace[2pt]
$19$ & $28700$ & $0$ & ($238840$, $22330$, $-84490$, $28042$, $-6594$, $-8911$, $217$, $329$)\\
 &  & $1$ & ($365940$, $141230$, $-338690$, $-139238$, $84016$, $37829$, $-1013$, $-1106$)\\
 &  & $2$ & ($524100$, $113450$, $-172850$, $18680$, $-31760$, $-26065$, $55$, $910$)\\
\addlinespace[2pt]
$20$ & $28700$ & $0$ & ($-106159200$, $3958500$, $92800120$, $12297096$, $-22584198$, $-6573112$, $448252$, $205632$)\\
 &  & $1$ & ($-245610250$, $16403850$, $210156070$, $24861656$, $-50992253$, $-14425687$, $1027127$, $451782$)\\
 &  & $2$ & ($-142733750$, $13286500$, $119686050$, $12641590$, $-28964045$, $-7988430$, $590655$, $250480$)\\
\addlinespace[2pt]
$21$ & $57400$ & $0$ & ($-2887080$, $2290120$, $2927120$, $-544936$, $-979944$, $-232792$, $19628$, $8428$)\\
 &  & $1$ & ($3742120$, $-579380$, $-3344880$, $-142796$, $857716$, $187378$, $-20132$, $-5682$)\\
 &  & $2$ & ($-12868200$, $2909300$, $12643050$, $580060$, $-3631260$, $-931330$, $78645$, $29770$)\\
\addlinespace[2pt]
$22$ & $57400$ & $0$ & ($-429240$, $-500640$, $726460$, $577276$, $-227864$, $-188300$, $-1862$, $6398$)\\
 &  & $1$ & ($3351660$, $1741360$, $-3100240$, $-1612764$, $728446$, $393520$, $-7452$, $-12142$)\\
 &  & $2$ & ($3307400$, $-1224600$, $-2024850$, $411540$, $348440$, $-21200$, $-11905$, $870$)\\
\addlinespace[2pt]
$23$ & $28700$ & $0$ & ($1772260$, $2311750$, $25760$, $-1158528$, $-569296$, $-61929$, $15526$, $2968$)\\
 &  & $1$ & ($8954310$, $10412450$, $-320440$, $-4957708$, $-2260331$, $-221849$, $62166$, $11228$)\\
 &  & $2$ & ($7593400$, $8823000$, $-182850$, $-4090870$, $-1866090$, $-180860$, $51615$, $9170$)\\
\addlinespace[2pt]
$24$ & $57400$ & $0$ & ($-14283360$, $-13039040$, $1359120$, $5240536$, $1860628$, $79772$, $-56896$, $-6272$)\\
 &  & $1$ & ($-5585460$, $22055160$, $15348820$, $-10889104$, $-9750142$, $-1555348$, $255734$, $57398$)\\
 &  & $2$ & ($11948100$, $41679900$, $15658550$, $-19039810$, $-13428130$, $-1865470$, $362385$, $73095$)\\
\end{longtable}\endgroup

\subsection{The norm data}\label{app:u}

\Cref{tab:u} lists $u_1,\dots,u_{10}\in\Lo$, and~\eqref{eq:NM} gives the matrix $\NM$ and the vector $\TT$ of \cref{lem:normdata}: column $j$ of $\NM$ is the exponent vector of $\Norm{\Lt/\Lo}{B_j}$ on $u_1,\dots,u_{10}$, up to sign, and $\TT$ is that of $2$.
\begin{table}[ht]\centering\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}r r >{\raggedright\arraybackslash}p{0.75\textwidth}@{}}\toprule
$i$ & $D_i$ & $(n_{i,0},\dots,n_{i,7})$\\\midrule
$1$ & $820$ & ($-11240$, $-3930$, $11410$, $4970$, $-2840$, $-1577$, $-13$, $57$)\\
$2$ & $820$ & ($144740$, $4910$, $-112770$, $-20720$, $23320$, $7193$, $-443$, $-218$)\\
$3$ & $410$ & ($-151490$, $-13740$, $114790$, $24900$, $-22370$, $-7289$, $414$, $219$)\\
$4$ & $820$ & ($1109580$, $-63670$, $-958820$, $-114980$, $233100$, $65447$, $-4742$, $-2042$)\\
$5$ & $164$ & ($428604$, $-30740$, $-362830$, $-41928$, $87380$, $24500$, $-1771$, $-766$)\\
$6$ & $820$ & ($17800$, $17460$, $-14690$, $-9890$, $2430$, $1782$, $13$, $-57$)\\
$7$ & $410$ & ($-1773690$, $126310$, $1512960$, $175320$, $-366800$, $-103292$, $7397$, $3237$)\\
$8$ & $820$ & ($-44757080$, $5683670$, $36575370$, $3213340$, $-8812930$, $-2344379$, $182619$, $73674$)\\
$9$ & $820$ & ($-49340$, $25970$, $28570$, $-7990$, $-5860$, $363$, $257$, $-23$)\\
$10$ & $205$ & ($-744505$, $-1104185$, $1381795$, $632240$, $-360460$, $-164188$, $5128$, $5033$)\\
\bottomrule\end{tabular}\vspace{3pt}
\caption{The elements $u_i=D_i^{-1}\sum_{k=0}^{7}n_{i,k}a^k$ of $\Lo$.  The elements $u_1,\dots,u_6$ generate the primes of $\Lo$ above $2$, $5$, $5$, $5$, $7$, $7$ with ramification indices $8$, $5$, $1$, $2$, $1$, $7$; $u_7,\dots,u_{10}$ are units.}\label{tab:u}
\end{table}

\begin{equation}\label{eq:NM}
\mbox{\scriptsize\setlength{\arraycolsep}{1.6pt}\renewcommand{\arraystretch}{0.95}$\displaystyle
\NM=\left(\begin{array}{rrrrrrrrrrrrrrrrrrrrrrrr}
1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
0 & 0 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
0 & 0 & 1 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
0 & 1 & 0 & 1 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
0 & 0 & 1 & -3 & -1 & 0 & 0 & 0 & 0 & 1 & -1 & 0 & 0 & 0 & 0 & 0 & -1 & 0 & 0 & 1 & 1 & 2 & -1 & 0\\
0 & 0 & -1 & 1 & 0 & -1 & 0 & 0 & -1 & -1 & 0 & -1 & 0 & 0 & 0 & 0 & 0 & -1 & 0 & 0 & 0 & -1 & 1 & 0\\
0 & 0 & 0 & 1 & 1 & 1 & 1 & 0 & 0 & -1 & 0 & 0 & 0 & 1 & 0 & 1 & 0 & 1 & -1 & 0 & -1 & 0 & 0 & 0\\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & -1 & -1
\end{array}\right),\qquad
\TT=\left(\begin{array}{r}8\\0\\0\\0\\0\\0\\-1\\-1\\1\\3\end{array}\right).$}
\end{equation}

\subsection{The primes above the auxiliary primes}\label{app:primesq}

\Cref{tab:primesq} describes the primes $\qQ_1,\dots,\qQ_m$ of $\Lt$ above each $q\in\cQ$ by their residue maps.  Since $q\nmid2\cdot5\cdot7\cdot41$, the prime $\qq=\qQ\cap\Lo$ is $(q,h_k(a))$ for an irreducible factor $h_k$ of $h\bmod q$ (the Dedekind--Kummer theorem), $b$ is $\qQ$-integral, and the primes of $\Lt$ above $\qq$ correspond to the irreducible factors of $\psi$ over $k(\qq)$.  To compute $\sym_{\qQ_k}(B_j)$ from the table, reduce the coefficients of $B_j$ modulo $q$ (they are $q$-integral), map $a$ to $x$ in $\Fq q[x]/(h_k)$ and $b$ to $r(x)$, or, in the rows marked ``cubic'' or ``quadratic'', to a root of that factor of $\psi$ over $\Fq q[x]/(h_k)$, and apply~\eqref{eq:symbol}.  The symbol does not depend on which root is chosen.

\begingroup\footnotesize\setlength{\tabcolsep}{4pt}\setlength{\abovetopsep}{4pt}
\begin{longtable}{@{}r r r r >{\raggedright\arraybackslash}p{0.38\textwidth} >{\raggedright\arraybackslash}p{0.30\textwidth}@{}}
\caption{The primes $\qQ_1,\dots,\qQ_m$ of $\Lt$ above the auxiliary primes $q$, in the order used for $\Mq$ and $\Iq$.  The prime $\qq_k=\qQ_k\cap\Lo$ is $(q,h_k(a))$, and $k(\qq_k)=\Fq q[x]/(h_k)$ with $a\mapsto x$.  The last column gives the residue of $b$: either $b\equiv r(a)\pmod{\qQ_k}$ with $r\in\Fq q[x]$ (then $f(\qQ_k)=\deg h_k$); or ``cubic'', when $\psi$ is irreducible over $k(\qq_k)$ and $\qQ_k=\qq_k\mathcal O_{\Lt}$; or ``quadratic'', when $\psi$ has one root in $k(\qq_k)$ and $\qQ_k$ is the prime above $\qq_k$ at which $b$ reduces to a root of the quadratic factor.  The column $\zeta_q$ gives the fifth root of unity of \eqref{eq:symbol}.}\label{tab:primesq}\\
\toprule $q$ & $\zeta_q$ & $k$ & $f(\qQ_k)$ & $h_k$ & residue of $b$\\\midrule\endfirsthead
\toprule $q$ & $\zeta_q$ & $k$ & $f(\qQ_k)$ & $h_k$ & residue of $b$\\\midrule\endhead
\bottomrule\endfoot
$11$ & $4$ & $1$ & $3$ & $x+7$ & cubic\\
 &  & $2$ & $3$ & $x+6$ & cubic\\
 &  & $3$ & $6$ & $x^{2}+3x+9$ & cubic\\
 &  & $4$ & $12$ & $x^{4}+10x^{3}+8x^{2}+2x+7$ & cubic\\
\addlinespace[3pt]
$101$ & $95$ & $1$ & $2$ & $x^{2}+46x+64$ & $b\equiv 70a+3$\\
 &  & $2$ & $2$ & $x^{2}+46x+64$ & $b\equiv 62$\\
 &  & $3$ & $2$ & $x^{2}+46x+64$ & $b\equiv 31a+15$\\
 &  & $4$ & $3$ & $x^{3}+54x^{2}+85x+97$ & $b\equiv 62$\\
 &  & $5$ & $3$ & $x^{3}+5x^{2}+71x+81$ & $b\equiv 62$\\
 &  & $6$ & $6$ & $x^{3}+5x^{2}+71x+81$ & quadratic\\
 &  & $7$ & $6$ & $x^{3}+54x^{2}+85x+97$ & quadratic\\
\addlinespace[3pt]
$131$ & $53$ & $1$ & $2$ & $x^{2}+23x+77$ & $b\equiv 56a+62$\\
 &  & $2$ & $2$ & $x^{2}+41x+41$ & $b\equiv 126a+36$\\
 &  & $3$ & $2$ & $x^{2}+23x+77$ & $b\equiv 75a+84$\\
 &  & $4$ & $2$ & $x^{2}+41x+41$ & $b\equiv 5a+110$\\
 &  & $5$ & $2$ & $x^{2}+23x+77$ & $b\equiv 89$\\
 &  & $6$ & $2$ & $x^{2}+41x+41$ & $b\equiv 89$\\
 &  & $7$ & $4$ & $x^{4}+71x^{3}+49x+99$ & $b\equiv 89$\\
 &  & $8$ & $4$ & $x^{4}+71x^{3}+49x+99$ & $b\equiv 31a^{3}+41a^{2}+96a+27$\\
 &  & $9$ & $4$ & $x^{4}+71x^{3}+49x+99$ & $b\equiv 100a^{3}+90a^{2}+35a+119$\\
\addlinespace[3pt]
$181$ & $59$ & $1$ & $1$ & $x+95$ & $b\equiv 141$\\
 &  & $2$ & $1$ & $x+69$ & $b\equiv 141$\\
 &  & $3$ & $1$ & $x+66$ & $b\equiv 141$\\
 &  & $4$ & $2$ & $x+95$ & quadratic\\
 &  & $5$ & $2$ & $x^{2}+177x+168$ & $b\equiv 142a+170$\\
 &  & $6$ & $2$ & $x^{2}+177x+168$ & $b\equiv 141$\\
 &  & $7$ & $2$ & $x+69$ & quadratic\\
 &  & $8$ & $2$ & $x+66$ & quadratic\\
 &  & $9$ & $2$ & $x^{2}+177x+168$ & $b\equiv 39a+14$\\
 &  & $10$ & $3$ & $x^{3}+140x^{2}+32x+148$ & $b\equiv 141$\\
 &  & $11$ & $6$ & $x^{3}+140x^{2}+32x+148$ & quadratic\\
\addlinespace[3pt]
$211$ & $107$ & $1$ & $6$ & $x^{6}+175x^{5}+47x^{4}+39x^{3}+188x^{2}+151x+31$ & $b\equiv 52a^{5}+158a^{4}+69a^{3}+54a^{2}+187a+135$\\
 &  & $2$ & $6$ & $x^{2}+40x+99$ & cubic\\
 &  & $3$ & $6$ & $x^{6}+175x^{5}+47x^{4}+39x^{3}+188x^{2}+151x+31$ & $b\equiv 125a^{5}+174a^{4}+149a^{3}+76a^{2}+90a+94$\\
 &  & $4$ & $6$ & $x^{6}+175x^{5}+47x^{4}+39x^{3}+188x^{2}+151x+31$ & $b\equiv 34a^{5}+90a^{4}+204a^{3}+81a^{2}+145a+150$\\
\addlinespace[3pt]
$251$ & $219$ & $1$ & $2$ & $x^{2}+121x+50$ & $b\equiv 196a+171$\\
 &  & $2$ & $2$ & $x^{2}+121x+50$ & $b\equiv 231$\\
 &  & $3$ & $2$ & $x^{2}+144x+228$ & $b\equiv 76a+60$\\
 &  & $4$ & $2$ & $x^{2}+121x+50$ & $b\equiv 55a+49$\\
 &  & $5$ & $2$ & $x^{2}+144x+228$ & $b\equiv 175a+160$\\
 &  & $6$ & $2$ & $x^{2}+144x+228$ & $b\equiv 231$\\
 &  & $7$ & $4$ & $x^{4}+241x^{3}+231x^{2}+27x+3$ & $b\equiv 28a^{3}+6a^{2}+242a+208$\\
 &  & $8$ & $4$ & $x^{4}+241x^{3}+231x^{2}+27x+3$ & $b\equiv 231$\\
 &  & $9$ & $4$ & $x^{4}+241x^{3}+231x^{2}+27x+3$ & $b\equiv 223a^{3}+245a^{2}+9a+12$\\
\addlinespace[3pt]
$271$ & $10$ & $1$ & $8$ & $x^{8}+4x^{7}+243x^{6}+103x^{5}+131x^{4}+18x^{3}+27x^{2}+62x+144$ & $b\equiv 46a^{7}+135a^{6}+61a^{5}+203a^{4}+261a^{3}+251a^{2}+166a+196$\\
 &  & $2$ & $8$ & $x^{8}+4x^{7}+243x^{6}+103x^{5}+131x^{4}+18x^{3}+27x^{2}+62x+144$ & $b\equiv 57$\\
 &  & $3$ & $8$ & $x^{8}+4x^{7}+243x^{6}+103x^{5}+131x^{4}+18x^{3}+27x^{2}+62x+144$ & $b\equiv 225a^{7}+136a^{6}+210a^{5}+68a^{4}+10a^{3}+20a^{2}+105a+234$\\
\addlinespace[3pt]
$311$ & $36$ & $1$ & $1$ & $x+301$ & $b\equiv 160$\\
 &  & $2$ & $1$ & $x+122$ & $b\equiv 160$\\
 &  & $3$ & $1$ & $x+249$ & $b\equiv 160$\\
 &  & $4$ & $1$ & $x+44$ & $b\equiv 160$\\
 &  & $5$ & $2$ & $x+249$ & quadratic\\
 &  & $6$ & $2$ & $x+122$ & quadratic\\
 &  & $7$ & $2$ & $x+44$ & quadratic\\
 &  & $8$ & $2$ & $x+301$ & quadratic\\
 &  & $9$ & $4$ & $x^{4}+221x^{3}+90x^{2}+50x+25$ & $b\equiv 206a^{3}+232a^{2}+166a+73$\\
 &  & $10$ & $4$ & $x^{4}+221x^{3}+90x^{2}+50x+25$ & $b\equiv 105a^{3}+79a^{2}+145a+15$\\
 &  & $11$ & $4$ & $x^{4}+221x^{3}+90x^{2}+50x+25$ & $b\equiv 160$\\
\addlinespace[3pt]
$331$ & $64$ & $1$ & $4$ & $x^{4}+253x^{3}+279x^{2}+96x+39$ & $b\equiv 258$\\
 &  & $2$ & $4$ & $x^{4}+253x^{3}+279x^{2}+96x+39$ & $b\equiv 25$\\
 &  & $3$ & $4$ & $x^{4}+82x^{3}+131x^{2}+316x+239$ & $b\equiv 312$\\
 &  & $4$ & $4$ & $x^{4}+82x^{3}+131x^{2}+316x+239$ & $b\equiv 25$\\
 &  & $5$ & $4$ & $x^{4}+82x^{3}+131x^{2}+316x+239$ & $b\equiv 258$\\
 &  & $6$ & $4$ & $x^{4}+253x^{3}+279x^{2}+96x+39$ & $b\equiv 312$\\
\addlinespace[3pt]
$401$ & $72$ & $1$ & $3$ & $x+276$ & cubic\\
 &  & $2$ & $21$ & $x^{7}+129x^{6}+57x^{5}+140x^{4}+117x^{3}+348x^{2}+230x+200$ & cubic\\
\addlinespace[3pt]
$431$ & $95$ & $1$ & $3$ & $x+154$ & cubic\\
 &  & $2$ & $21$ & $x^{7}+281x^{6}+229x^{5}+339x^{4}+236x^{3}+420x^{2}+379x+201$ & cubic\\
\addlinespace[3pt]
$461$ & $88$ & $1$ & $1$ & $x+122$ & $b\equiv 367$\\
 &  & $2$ & $2$ & $x+122$ & quadratic\\
 &  & $3$ & $3$ & $x^{3}+354x^{2}+309x+22$ & $b\equiv 367$\\
 &  & $4$ & $4$ & $x^{4}+450x^{3}+435x^{2}+253x+405$ & $b\equiv 97a^{3}+253a^{2}+241a+279$\\
 &  & $5$ & $4$ & $x^{4}+450x^{3}+435x^{2}+253x+405$ & $b\equiv 367$\\
 &  & $6$ & $4$ & $x^{4}+450x^{3}+435x^{2}+253x+405$ & $b\equiv 364a^{3}+208a^{2}+220a+183$\\
 &  & $7$ & $6$ & $x^{3}+354x^{2}+309x+22$ & quadratic\\
\addlinespace[3pt]
$541$ & $48$ & $1$ & $3$ & $x+52$ & cubic\\
 &  & $2$ & $21$ & $x^{7}+493x^{6}+304x^{5}+254x^{4}+177x^{3}+12x^{2}+216x+190$ & cubic\\
\addlinespace[3pt]
$601$ & $423$ & $1$ & $1$ & $x+350$ & $b\equiv 127$\\
 &  & $2$ & $1$ & $x+545$ & $b\equiv 127$\\
 &  & $3$ & $2$ & $x+545$ & quadratic\\
 &  & $4$ & $2$ & $x+350$ & quadratic\\
 &  & $5$ & $6$ & $x^{6}+311x^{5}+258x^{4}+565x^{3}+213x^{2}+416x+192$ & $b\equiv 127$\\
 &  & $6$ & $6$ & $x^{6}+311x^{5}+258x^{4}+565x^{3}+213x^{2}+416x+192$ & $b\equiv 85a^{5}+502a^{4}+469a^{3}+269a^{2}+185a+169$\\
 &  & $7$ & $6$ & $x^{6}+311x^{5}+258x^{4}+565x^{3}+213x^{2}+416x+192$ & $b\equiv 516a^{5}+99a^{4}+132a^{3}+332a^{2}+416a+184$\\
\addlinespace[3pt]
$631$ & $242$ & $1$ & $3$ & $x^{3}+152x^{2}+58x+174$ & $b\equiv 124a^{2}+330a+387$\\
 &  & $2$ & $3$ & $x^{3}+152x^{2}+58x+174$ & $b\equiv 47a^{2}+442a+423$\\
 &  & $3$ & $3$ & $x^{3}+152x^{2}+58x+174$ & $b\equiv 460a^{2}+490a+325$\\
 &  & $4$ & $3$ & $x+494$ & cubic\\
 &  & $5$ & $6$ & $x^{2}+325x+318$ & cubic\\
 &  & $6$ & $6$ & $x^{2}+295x+430$ & cubic\\
\addlinespace[3pt]
$661$ & $247$ & $1$ & $2$ & $x^{2}+300x+466$ & $b\equiv 657$\\
 &  & $2$ & $2$ & $x^{2}+300x+466$ & $b\equiv 129a+447$\\
 &  & $3$ & $2$ & $x^{2}+300x+466$ & $b\equiv 532a+85$\\
 &  & $4$ & $3$ & $x^{3}+493x^{2}+437x+378$ & $b\equiv 657$\\
 &  & $5$ & $3$ & $x^{3}+533x^{2}+265x+305$ & $b\equiv 657$\\
 &  & $6$ & $6$ & $x^{3}+533x^{2}+265x+305$ & quadratic\\
 &  & $7$ & $6$ & $x^{3}+493x^{2}+437x+378$ & quadratic\\
\addlinespace[3pt]
\end{longtable}\endgroup

\subsection{The symbol matrices}\label{app:Mq}

\Cref{tab:Mq} gives the matrices $\Mq$.  Each row is written as a string of $24$ digits, the entries $\sym_{\qQ_k}(B_1),\dots,\sym_{\qQ_k}(B_{24})$ in blocks of six.

\begin{table}[p]\centering\footnotesize\setlength{\tabcolsep}{4pt}
\caption{The symbol matrices $\Mq=\big(\sym_{\qQ_k}(B_j)\big)_{k,j}$; row $k$ corresponds to $\qQ_k$ of \cref{tab:primesq}.}\label{tab:Mq}
\begin{tabular}{@{}r r l @{\hspace{2.5em}} r r l@{}}
\toprule $q$ & $k$ & row $k$ of $\Mq$ & $q$ & $k$ & row $k$ of $\Mq$\\\midrule
11 & 1 & $144001\,142242\,010001\,404011$ & 311 & 1 & $311321\,410132\,100114\,413410$\\
 & 2 & $043014\,144314\,000033\,022200$ &  & 2 & $321040\,222331\,103222\,340404$\\
 & 3 & $144040\,242132\,010414\,443102$ &  & 3 & $142243\,341213\,134203\,002413$\\
 & 4 & $423444\,024144\,030112\,241242$ &  & 4 & $244130\,300423\,123321\,310100$\\
101 & 1 & $200013\,143414\,104402\,411324$ &  & 5 & $011441\,111124\,401110\,244402$\\
 & 2 & $303444\,213421\,344214\,433220$ &  & 6 & $003421\,103024\,402331\,210421$\\
 & 3 & $321021\,223414\,142330\,424010$ &  & 7 & $013000\,400112\,422431\,341242$\\
 & 4 & $210331\,203010\,220031\,324004$ &  & 8 & $002020\,404332\,420001\,434231$\\
 & 5 & $230214\,040022\,204012\,400441$ &  & 9 & $303243\,344331\,323100\,340023$\\
 & 6 & $132313\,024112\,341234\,212001$ &  & 10 & $032020\,210240\,300334\,243401$\\
 & 7 & $303223\,213111\,310442\,411110$ &  & 11 & $004042\,430013\,442003\,443123$\\
131 & 1 & $224021\,323221\,200342\,200224$ & 331 & 1 & $240331\,440413\,012204\,431044$\\
 & 2 & $411130\,422214\,222323\,032044$ &  & 2 & $233024\,043042\,132300\,432444$\\
 & 3 & $340132\,004334\,242302\,302410$ &  & 3 & $011042\,411211\,421423\,340101$\\
 & 4 & $020013\,212041\,242210\,434410$ &  & 4 & $033232\,233422\,131402\,220221$\\
 & 5 & $333001\,124221\,113201\,014133$ &  & 5 & $003013\,401242\,043301\,124011$\\
 & 6 & $412310\,414203\,131004\,212340$ &  & 6 & $201134\,243441\,421430\,113344$\\
 & 7 & $031041\,314421\,232204\,033302$ & 401 & 1 & $312311\,313043\,010134\,421200$\\
 & 8 & $003233\,123001\,441342\,004440$ &  & 2 & $321022\,024234\,040421\,134300$\\
 & 9 & $002440\,300120\,442242\,444412$ & 431 & 1 & $131203\,134344\,010403\,404202$\\
181 & 1 & $112122\,200331\,413131\,212421$ &  & 2 & $441024\,142322\,040102\,101303$\\
 & 2 & $333333\,032010\,400024\,420014$ & 461 & 1 & $140404\,023221\,010120\,001432$\\
 & 3 & $023103\,101232\,421220\,033413$ &  & 2 & $211202\,434241\,010304\,330401$\\
 & 4 & $032333\,043342\,102013\,203144$ &  & 3 & $431341\,004232\,033213\,230123$\\
 & 5 & $242224\,343331\,142321\,423001$ &  & 4 & $440032\,412004\,040310\,142440$\\
 & 6 & $144034\,212423\,312113\,021400$ &  & 5 & $240421\,144241\,012222\,324000$\\
 & 7 & $422211\,122234\,100244\,124104$ &  & 6 & $332302\,010021\,023100\,414001$\\
 & 8 & $143334\,414223\,104144\,314121$ &  & 7 & $044241\,422144\,032341\,224213$\\
 & 9 & $442041\,422333\,131214\,324311$ & 541 & 1 & $420114\,021441\,040033\,123334$\\
 & 10 & $201413\,420423\,222324\,021422$ &  & 2 & $241002\,142442\,010022\,432221$\\
 & 11 & $342243\,021443\,323032\,130324$ & 601 & 1 & $230421\,311141\,300112\,422221$\\
211 & 1 & $014311\,000112\,040344\,430414$ &  & 2 & $434140\,431122\,321234\,321211$\\
 & 2 & $242424\,341241\,010402\,404112$ &  & 3 & $240343\,443022\,214204\,403213$\\
 & 3 & $123443\,444343\,034104\,302143$ &  & 4 & $411203\,131001\,240102\,223111$\\
 & 4 & $303104\,044303\,021210\,424441$ &  & 5 & $303430\,242321\,300113\,011343$\\
251 & 1 & $230434\,011221\,234434\,241222$ &  & 6 & $400324\,304442\,144303\,224343$\\
 & 2 & $320131\,143324\,101334\,343020$ &  & 7 & $342304\,304222\,141002\,011223$\\
 & 3 & $432321\,231334\,201213\,041222$ & 631 & 1 & $230014\,304243\,001043\,214004$\\
 & 4 & $340421\,241400\,240312\,302220$ &  & 2 & $442001\,133241\,032340\,201441$\\
 & 5 & $220312\,244313\,244334\,002142$ &  & 3 & $402433\,342420\,042240\,421342$\\
 & 6 & $403010\,330043\,120330\,444434$ &  & 4 & $111412\,212042\,040034\,123424$\\
 & 7 & $442332\,301142\,423002\,314434$ &  & 5 & $002213\,104414\,000232\,022143$\\
 & 8 & $331044\,203422\,200340\,022321$ &  & 6 & $234103\,134244\,040321\,134311$\\
 & 9 & $042210\,014304\,402421\,011200$ & 661 & 1 & $001423\,123341\,234420\,444042$\\
271 & 1 & $430221\,432124\,014124\,312024$ &  & 2 & $311110\,434124\,400002\,424313$\\
 & 2 & $342244\,240011\,000000\,000000$ &  & 3 & $322321\,233310\,421220\,203114$\\
 & 3 & $233140\,430142\,041431\,243031$ &  & 4 & $334034\,100114\,342314\,213120$\\
 &  &  &  & 5 & $434424\,134030\,321124\,301333$\\
 &  &  &  & 6 & $134031\,133022\,214442\,440330$\\
 &  &  &  & 7 & $212100\,343224\,233143\,140413$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The sets \texorpdfstring{$\Iq$}{I(q)}}\label{app:Iq}

The vectors $(x_1,\dots,x_m)$ of each $\Iq$ are listed in lexicographic order, each written as the string $x_1x_2\cdots x_m$; coordinate $k$ refers to the prime $\qQ_k$ of \cref{tab:primesq}.

{\footnotesize
\medskip\noindent$q=11$, $m=4$, $\#I(11)=1$:\quad 1124

\medskip\noindent$q=101$, $m=7$, $\#I(101)=16$:\quad 0023440 0024304 0342211 0431212 0432121 1241442 1244124 2003440 2004304 2320443 2324034 3401212 3402121 4211442 4214124 4302211

\medskip\noindent$q=131$, $m=9$, $\#I(131)=112$:\quad 011110202 011110220 013442202 013442220 022401234 022401243 023342234 023342243 023441301 023441310 033242234 033242243 042201234 042201243 043142202 043142220 043241301 043241310 101101202 101101220 104324202 104324220 110110202 110110220 111001202 111001220 124322414 124322441 134024202 134024220 134222414 134222441 203324234 203324243 204210234 204210243 204314301 204314310 213422414 213422441 220401234 220401243 224010234 224010243 224411103 224411130 233024234 233024243 233321013 233321031 233420144 234014301 234014310 240201234 240201243 243122414 243122441 243320144 244211103 244211130 302324234 302324243 310442202 310442220 312422414 312422441 320342234 320342243 320441301 320441310 323312013 323312031 324302144 330242234 330242243 332024234 332024243 332321013 332321031 332420144 333212013 333212031 334202144 340142202 340142220 340241301 340241310 342122414 342122441 342320144 401324202 401324220 402210234 402210243 402314301 402314310 421322414 421322441 422010234 422010243 422411103 422411130 423302144 431024202 431024220 431222414 431222441 432014301 432014310 433202144 442211103 442211130

\medskip\noindent$q=181$, $m=11$, $\#I(181)=59$:\quad 00010411303 00013411003 01211204444 01214204144 02111240444 02114240144 03312333203 03313033430 03314033330 03411332344 03413332144 04311323344 04313323144 10201214444 10204214144 11200304421 11204304021 11300303412 11304303012 12001241444 12004241144 12100340421 12104340021 12201344312 12203344112 13100330412 13104330012 20141210444 20144210144 21041201444 21044201144 21140300421 21144300021 21241304312 21243304112 22141340312 22143340112 30332313203 30333013430 30334013330 30431312344 30433312144 31130300412 31134300012 33032331203 33033031430 33034031330 33430432303 33433432003 34031321344 34033321144 34330423303 34333423003 40321313344 40323313144 43021331344 43023331144 43320433303 43323433003

\medskip\noindent$q=211$, $m=4$, $\#I(211)=24$:\quad 0201 0210 0224 0233 0242 1200 1214 1223 1232 1241 2204 2213 2231 2240 3203 3212 3221 3230 3244 4202 4211 4220 4234 4243

\medskip\noindent$q=251$, $m=9$, $\#I(251)=172$:\quad 011431000 012430113 012430311 013411000 013420113 013420311 013443131 014433131 020332131 023302131 023334014 023334410 031222023 031222320 031240041 031240140 032212023 032212320 032230244 032230442 033220244 033220442 033243014 033243410 034210041 034210140 034233014 034233410 041131023 041131320 043111023 043111320 100423041 100423140 101422104 101422401 102403041 102403140 102412104 102412401 110314023 110314320 110341000 111304023 111304320 112321203 112321302 114301000 120223023 120223320 121240104 121240401 122203023 122203320 124210104 124210401 141031023 141031320 143011023 143011320 200323244 200323442 200341113 200341311 202303244 202303442 202321014 202321410 204301113 204301311 211231203 211231302 212230014 212230410 213211203 213211302 213220014 213220410 213243032 213243230 214233032 214233230 220123023 220123320 221140104 221140401 222103023 222103320 224110104 224110401 231022023 231022320 231040041 231040140 232012023 232012320 232030244 232030442 233020244 233020442 233043014 233043410 234010041 234010140 234033014 234033410 244442014 244442410 300223244 300223442 300241113 300241311 302203244 302203442 302221014 302221410 304201113 304201311 310114023 310114320 310141000 311104023 311104320 312121203 312121302 314101000 320032131 323002131 323034014 323034410 330423014 330423410 330441131 332403014 332403410 332421032 332421230 334401131 340332014 340332410 343302014 343302410 400123041 400123140 401122104 401122401 402103041 402103140 402112104 402112401 411031000 412030113 412030311 413011000 413020113 413020311 413043131 414033131 422444014 422444410 424424014 424424410 430323014 430323410 430341131 432303014 432303410 432321032 432321230 434301131 444242014 444242410

\medskip\noindent$q=271$, $m=3$, $\#I(271)=5$:\quad 020 124 223 322 421

\medskip\noindent$q=311$, $m=11$, $\#I(311)=240$:\quad 00131242044 00131242404 00314212044 00314212404 01032142044 01032142404 01230142012 01230142102 01230142242 01230142422 01240132341 01240132431 01304122044 01304122404 01324102012 01324102102 01324102242 01324102422 01344132030 01344132300 01423102341 01423102431 01433142030 01433142300 02131042012 02131042102 02131042242 02131042422 02141032341 02141032431 02314012012 02314012102 02314012242 02314012422 02413012341 02413012431 03012412044 03012412404 03101422044 03101422404 03121402012 03121402102 03121402242 03121402422 03141432030 03141432300 03210412012 03210412102 03210412242 03210412422 03413412030 03413412300 04121302341 04121302431 04131342030 04131342300 04210312341 04210312431 04314312030 04314312300 10032241044 10032241404 10230241012 10230241102 10230241242 10230241422 10240231341 10240231431 10304221044 10304221404 10324201012 10324201102 10324201242 10324201422 10344231030 10344231300 10423201341 10423201431 10433241030 10433241300 12032041012 12032041102 12032041242 12032041422 12042031341 12042031431 12304021012 12304021102 12304021242 12304021422 12403021341 12403021431 12443031012 12443031102 13002421044 13002421404 13022401012 13022401102 13022401242 13022401422 13042431030 13042431300 13200421012 13200421102 13200421242 13200421422 13403421030 13403421300 14022301341 14022301431 14032341030 14032341300 14200321341 14200321431 14240331012 14240331102 14304321030 14304321300 14423301012 14423301102 20131240012 20131240102 20131240242 20131240422 20141230341 20141230431 20314210012 20314210102 20314210242 20314210422 20413210341 20413210431 21032140012 21032140102 21032140242 21032140422 21042130341 21042130431 21304120012 21304120102 21304120242 21304120422 21403120341 21403120431 21443130012 21443130102 23012410012 23012410102 23012410242 23012410422 23101420012 23101420102 23101420242 23101420422 24012310341 24012310431 24101320341 24101320431 24141330012 24141330102 24413310012 24413310102 30012214044 30012214404 30101224044 30101224404 30121204012 30121204102 30121204242 30121204422 30141234030 30141234300 30210214012 30210214102 30210214242 30210214422 30413214030 30413214300 31002124044 31002124404 31022104012 31022104102 31022104242 31022104422 31042134030 31042134300 31200124012 31200124102 31200124242 31200124422 31403124030 31403124300 32012014012 32012014102 32012014242 32012014422 32101024012 32101024102 32101024242 32101024422 34012314030 34012314300 34101324030 34101324300 40121203341 40121203431 40131243030 40131243300 40210213341 40210213431 40314213030 40314213300 41022103341 41022103431 41032143030 41032143300 41200123341 41200123431 41240133012 41240133102 41304123030 41304123300 41423103012 41423103102 42012013341 42012013431 42101023341 42101023431 42141033012 42141033102 42413013012 42413013102 43012413030 43012413300 43101423030 43101423300 44121303012 44121303102 44210313012 44210313102

\medskip\noindent$q=331$, $m=6$, $\#I(331)=21$:\quad 001124 012023 023422 034321 040220 102113 113012 130310 203102 214001 220400 231304 242203 310040 321444 332343 343242 400130 422433 433332 444231

\medskip\noindent$q=401$, $m=2$, $\#I(401)=1$:\quad 12

\medskip\noindent$q=431$, $m=2$, $\#I(431)=1$:\quad 00

\medskip\noindent$q=461$, $m=7$, $\#I(461)=84$:\quad 0103243 0104233 0110132 0111122 0112112 0113102 0114142 0120041 0121031 0123011 0124001 0131440 0132430 0133420 0134410 0143334 1001123 1002113 1010042 1014002 1021441 1022431 1023421 1024411 1033330 1040224 1041214 1042204 1043244 1044234 2400043 2401033 2402023 2403013 2404003 2411442 2412432 2413422 2414412 2422341 2423331 2424321 2433240 2434230 2440134 2441124 2442114 2443104 3300403 3310312 3311302 3312342 3313332 3314322 3320221 3321211 3322201 3323241 3324231 3331120 3332110 3340044 3342024 3344004 4200313 4201303 4203333 4211212 4213242 4214232 4220131 4221121 4222111 4223101 4230040 4231030 4232020 4233010 4234000 4240404 4241444 4242434 4243424 4244414

\medskip\noindent$q=541$, $m=2$, $\#I(541)=1$:\quad 12

\medskip\noindent$q=601$, $m=7$, $\#I(601)=120$:\quad 0022200 0022214 0022223 0022232 0022241 0112101 0112110 0112124 0112133 0112142 0202002 0202020 0202034 0202043 0342403 0342412 0342421 0342430 0342444 0432304 0432313 0432322 0432331 0432340 1021101 1021110 1021124 1021133 1021142 1111002 1111011 1111020 1201403 1201412 1201421 1201430 1201444 1341304 1341313 1341322 1341331 1341340 1431200 1431214 1431223 1431232 1431241 2020002 2020020 2020034 2020043 2110403 2110412 2110421 2110430 2110444 2200304 2200313 2200322 2200331 2200340 2340200 2340214 2340223 2340232 2340241 2430101 2430110 2430124 2430133 2430142 3024403 3024412 3024421 3024430 3024444 3114304 3114313 3114322 3114331 3114340 3204200 3204214 3204223 3204232 3204241 3344101 3344110 3344124 3344142 3434002 3434011 3434020 3434034 3434043 4023304 4023313 4023322 4023331 4023340 4113200 4113214 4113223 4113232 4113241 4203101 4203110 4203124 4203133 4203142 4343002 4343011 4343020 4343034 4343043 4433403 4433412 4433421 4433430 4433444

\medskip\noindent$q=631$, $m=6$, $\#I(631)=25$:\quad 004311 013311 022311 031311 040311 103311 112311 121311 130311 144311 202311 211311 220311 234311 243311 301311 310311 324311 333311 342311 400311 414311 423311 432311 441311

\medskip\noindent$q=661$, $m=7$, $\#I(661)=68$:\quad 0020443 0021302 0022211 0023120 0024034 0110443 0114034 0200443 0201302 0202211 0203120 0204034 1010303 1011212 1012121 1013030 1100303 1101212 1102121 1103030 1240303 1241212 1242121 1243030 1331212 1332121 1420303 1421212 1422121 1423030 2000213 2002031 2141122 2230213 2232031 2320213 2322031 2411122 3040123 3041032 3042441 3044214 3130123 3131032 3220123 3221032 3310123 3311032 3400123 3401032 3402441 3404214 4031442 4032301 4033210 4034124 4121442 4122301 4123210 4124124 4211442 4212301 4213210 4214124 4301442 4302301 4303210 4304124

}

\subsection{The affine space and the last stages of the sieve}\label{app:affine}

The affine space $\mathcal A$ of \cref{thm:sieve}, cut out by (N) and (V), is $\{c_0+\sum_{k=1}^{10}\lambda_kd_k:\lambda\in\F_5^{10}\}$ with
\begin{equation}\label{eq:affine}
\mbox{\small$\begin{gathered}
c_0=(302030\,000410\,030430\,000000),\\
\begin{array}{r@{\;=\;}l@{\qquad}r@{\;=\;}l}
d_{1} & (000000\,004001\,000000\,000000) & d_{2} & (000000\,000000\,100000\,000000)\\
d_{3} & (000000\,000000\,001000\,000000) & d_{4} & (000000\,000410\,020131\,000000)\\
d_{5} & (000000\,000000\,010000\,100000) & d_{6} & (000000\,000000\,000010\,010000)\\
d_{7} & (000000\,000000\,010010\,001000) & d_{8} & (000000\,000410\,030100\,000100)\\
d_{9} & (000000\,000140\,010010\,000010) & d_{10} & (000000\,000000\,040100\,000001)\\
\end{array}
\end{gathered}$}
\end{equation}
written in blocks of six coordinates.  \Cref{tab:survivors} lists the vectors that survive the conditions at $181$, $311$ and $131$.

\begin{table}[ht]\centering\footnotesize
\begin{tabular}{@{}r l l c@{}}\toprule
 & $c$ (in blocks of six coordinates) & $M_{251}\,c$ & in $I(251)$?\\\midrule
1 & $302030\,000320\,011031\,244441$ & $222112131$ & no\\
2 & $302030\,000320\,041432\,301231$ & $343320032$ & no\\
3 & $302030\,000320\,043300\,001212$ & $232044104$ & no\\
4 & $302030\,000320\,044042\,213014$ & $413002343$ & no\\
5 & $302030\,000320\,100103\,424024$ & $034210343$ & no\\
6 & $302030\,000320\,424131\,241224$ & $440232410$ & no\\
7 & $302030\,004411\,440432\,434023$ & $211213131$ & no\\
8 & $302030\,003002\,121342\,143032$ & $001022302$ & no\\
9 & $302030\,003002\,422133\,003430$ & $404124131$ & no\\
10 & $302030\,002143\,032234\,342123$ & $102430320$ & no\\
11 & $302030\,002143\,004230\,043132$ & $423420401$ & no\\
12 & $302030\,002143\,112440\,031020$ & $334410041$ & no\\
13 & $302030\,002143\,114411\,403420$ & $214224122$ & no\\
14 & $302030\,002143\,440111\,141204$ & $234042122$ & no\\
15 & $302030\,002143\,441223\,104114$ & $331413014$ & no\\
16 & $302030\,001234\,101442\,432003$ & $030223410$ & no\\
17 & $302030\,001234\,131344\,411020$ & $213243230$ & yes\\
18 & $302030\,001234\,230234\,044301$ & $400141113$ & no\\
19 & $302030\,001234\,204033\,330231$ & $133111230$ & no\\
\bottomrule\end{tabular}\vspace{3pt}
\caption{The $19$ vectors $c\in\mathcal A$ with $\Mq c\in\Iq$ for $q=181,311,131$, and their images under $M_{251}$, written as digit strings.  Only the $17$th satisfies the condition at $251$; its image under $M_{101}$ is $1423030\notin I(101)$.}\label{tab:survivors}
\end{table}

\section{The class number of \texorpdfstring{$\Lt$}{L24}}\label{app:classnumber}

This appendix proves \cref{thm:classnumber}.  Minkowski's bound for $\Lt$ is about $1.42\cdot10^{15}$, so a proof that examines every prime ideal below it is out of reach.  We use instead a criterion of Belabas, Diaz y Diaz and Friedman~\cite[Theorem~5.1]{BDF08}, deduced from Weil's explicit formula, under which it is enough to examine the prime ideals of norm at most $10^7$.  In this appendix the letters $h$, $g$, $c$, $m$, $n$, $f$, $F$, $S_i$, $T$, $L$, $\chi$, $\Phi$ and $\pe$ denote the objects defined below, not those of the same or similar names in the body of the paper.

\subsection{The criterion}\label{app:criterion}

Let $K$ be a number field of degree $n$, with $r_1$ real places, $r_2$ complex places and discriminant $d_K$.  For a prime ideal $\pe$ of $K$ let $\Nm\pe$ be its absolute norm, and let $\gamma=0.5772\ldots$ be Euler's constant.  Let $c>0$, let $J\ge1$, and let $a_0,\dots,a_{J-1}$ be real numbers, not all zero.  Put
\begin{equation}\label{eq:testh}
h(y)=\sum_{j=0}^{J-1}a_j\cos\Big(\frac{2\pi jy}{c}\Big)\ \text{ for }|y|\le\frac c2,\qquad h(y)=0\ \text{ for }|y|>\frac c2,
\end{equation}
and let $g=h*h$, that is, $g(x)=\int_{\R}h(y)h(x-y)\,dy$.  Then $g$ is real, even and continuous, $g(x)=0$ for $|x|\ge c$, and $g(0)=\int_\R h^2>0$.  Put $\tilde g=g/g(0)$, let $\kappa(x)=r_1/(1+\cosh x)+n/\sinh x$ for $x>0$, and
\begin{multline}\label{eq:R}
R=r_1+n(\gamma+\log4\pi)-\log|d_K|-\int_0^\infty\big(1-\tilde g(x)\big)\kappa(x)\,dx\\
+\sum_{\pe}\ \sum_{\substack{m\ge1\\ \Nm\pe^m<e^c}}\frac{4\log\Nm\pe}{\Nm\pe^m+1}\,\tilde g(m\log\Nm\pe),
\end{multline}
where $\pe$ runs over the prime ideals of $K$.  The integral converges: its integrand is bounded near $0$, because $g$ is Lipschitz, and equals $\kappa(x)$ for $x\ge c$.  The number $R$ depends only on $K$, $c$ and the $a_j$, not on the class group of $K$.

\begin{proposition}[Belabas, Diaz y Diaz and Friedman]\label{prop:criterion}
If $R>0$, then the classes of the prime ideals of $K$ of norm less than $e^c$ generate the class group of $K$.
\end{proposition}

\begin{proof}
This is~\cite[Theorem~5.1]{BDF08} with $T=e^c$ and $f$ the restriction of $\tilde g$ to $[0,\infty)$: since $2\cosh^2(x/2)=1+\cosh x$, the inequality~(16) of~\cite{BDF08} is $R>0$.  The hypotheses of that theorem hold.  The function $f$ is supported on $[0,c]$ and $f(0)=1$.  Its Fourier cosine transform is $2\int_0^\infty\tilde g(x)\cos(xt)\,dx=\hat h(t)^2/g(0)\ge0$, where $\hat h(t)=\int_\R h(y)e^{-ity}\,dy$ is real because $h$ is real and even.  And $F(x)=\tilde g(x)/\cosh(x/2)$ is even, continuous, compactly supported, and real-analytic on $[0,c]$ (by~\eqref{eq:gclosed} below) and on $[c,\infty)$, so it satisfies the conditions of Weil's formula in the form of Poitou~\cite[Th\'eor\`eme, p.~6-06]{Poitou}.

For the reader's convenience we recall the argument.  Let $H$ be the subgroup of the class group generated by the classes of the prime ideals of norm less than $e^c$, and suppose that $H$ is a proper subgroup.  Then there is a nontrivial character $\chi$ of the class group that is trivial on $H$.  Put $\Gamma_\R(s)=\pi^{-s/2}\Gamma(s/2)$ and $\Gamma_{\mathbb C}(s)=2(2\pi)^{-s}\Gamma(s)$, and let $\Lambda(s,\chi)=|d_K|^{s/2}\Gamma_\R(s)^{r_1}\Gamma_{\mathbb C}(s)^{r_2}L(s,\chi)$ be the completed $L$-function.  Since $\chi$ is unramified at every place, $\Lambda(s,\chi)$ has the same gamma factors as the Dedekind zeta function of $K$.  It is entire, of order $1$, and satisfies $\Lambda(s,\chi)=W(\chi)\Lambda(1-s,\bar\chi)$ with $|W(\chi)|=1$.  Poitou's proof of Weil's formula for the Dedekind zeta function~\cite[\S1]{Poitou}, including his bound on the horizontal segments of the contour (his Proposition~1), carries over to $\Lambda(s,\chi)$ with two changes: the functional equation relates $\Lambda(s,\chi)$ to $\Lambda(1-s,\bar\chi)$, and there is no pole.  With $\Phi(s)=\int_\R F(x)e^{(s-1/2)x}\,dx$ it gives
\begin{equation}\label{eq:EF}
\sum_\rho\Phi(\rho)=\log|d_K|-A(F)-2\sum_{\pe}\sum_{m\ge1}\operatorname{Re}\big(\chi(\pe)^m\big)\frac{\log\Nm\pe}{\Nm\pe^{m/2}}F(m\log\Nm\pe),
\end{equation}
where $\rho$ runs over the zeros of $L(s,\chi)$ with $0<\operatorname{Re}\rho<1$, counted with multiplicity and summed symmetrically in $\operatorname{Im}\rho$, and
\[
A(F)=\frac{\pi r_1}{2}+n(\gamma+\log8\pi)-r_1\int_0^\infty\frac{1-F(x)}{2\cosh(x/2)}\,dx-n\int_0^\infty\frac{1-F(x)}{2\sinh(x/2)}\,dx
\]
(see also~\cite{Weil52}, \cite[Chapter~XVII]{Lang} and~\cite[(3)]{BDF08}).  A term of the prime sum with $F(m\log\Nm\pe)\ne0$ has $\Nm\pe\le\Nm\pe^m<e^c$, so $\chi(\pe)=1$ there.  On the other side, $\operatorname{Re}\Phi(\rho)\ge0$ whenever $0<\operatorname{Re}\rho<1$.  Indeed, write $\rho=\frac12+\sigma+i\tau$ with $|\sigma|<\frac12$.  Then
\[
\operatorname{Re}\Phi(\rho)=\int_\R\tilde g(x)\mu_\sigma(x)\cos(\tau x)\,dx\qquad\text{with }\mu_\sigma(x)=\frac{\cosh(\sigma x)}{\cosh(x/2)}.
\]
The Fourier transform of $\mu_\sigma$ is $2\pi\cos(\pi\sigma)\cosh(\pi\xi)/|\cosh(\pi(\xi+i\sigma))|^2>0$, and $\hat g=\hat h^2\ge0$, so Parseval's formula gives $\operatorname{Re}\Phi(\rho)\ge0$.  (Alternatively, positivity on the strip follows from positivity on the line $\operatorname{Re}s=1$ by the maximum principle~\cite[p.~6-08]{Poitou}, \cite[\S5]{BDF08}.)  Finally, $2N^{-m/2}/\cosh(\frac m2\log N)=4/(N^m+1)$ for $N=\Nm\pe$, and the identities
\[
\int_0^\infty\big(1-\operatorname{sech}u\big)\operatorname{sech}u\,du=\frac\pi2-1,\qquad\int_0^\infty\frac{1-\operatorname{sech}u}{\sinh u}\,du=\log2
\]
give $A(F)=r_1+n(\gamma+\log4\pi)-\int_0^\infty(1-\tilde g)\kappa$.  So the real part of the right side of~\eqref{eq:EF} is $-R$, and $0\le-R$, which contradicts $R>0$.
\end{proof}

For the computation we use the following closed form, which is elementary (substitute $y=u+x/2$ and use the product-to-sum formulas).  Put $\omega_j=2\pi j/c$.  For $0\le x\le c$,
\begin{equation}\label{eq:gclosed}
g(x)=(c-x)\sum_{j=0}^{J-1}\beta_j\cos(\omega_jx)+\sum_{i=1}^{J-1}S_i\sin(\omega_ix),
\end{equation}
with $\beta_0=a_0^2$, $\beta_j=a_j^2/2$ for $j\ge1$, and
\[
S_i=-\frac{a_i^2}{2\omega_i}-2a_i\sum_{\substack{0\le k<J\\ k\ne i}}(-1)^{i+k}a_k\frac{\omega_i}{\omega_i^2-\omega_k^2}.
\]

\subsection{The computation for \texorpdfstring{$\Lt$}{L24}}\label{app:cn-computation}

We apply \cref{prop:criterion} to $K=\Lt$, with $n=24$, $r_1=2$, $r_2=11$ and $d_K=-2^{44}\cdot5^{20}\cdot7^{23}$ (\cref{lem:fields}), with $T=10^7$ and $c=\log T$, and with $J=20$ and the coefficients $a_j$ of \cref{tab:aj}.  The $a_j$ were found as follows.  Both $g(0)$ and $R\,g(0)$ are quadratic forms in $(a_0,\dots,a_{J-1})$, so the coefficients that maximize $R$ form the top eigenvector of a generalized symmetric eigenvalue problem.  We solved it in floating point for $J=20$ and $c=\log10^7$, normalized the eigenvector to $a_0=1$ and rounded it to eight decimal places.  The proof uses only the printed values, read as exact rational numbers.  The same floating-point computation shows that for $J=20$ the maximum of $R$ changes sign between $c=15.75$ and $c=16$, which is why we took the round bound $T=10^7$, with $c=16.118\ldots$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}r@{\quad}l@{\qquad\qquad}r@{\quad}l@{\qquad\qquad}r@{\quad}l@{\qquad\qquad}r@{\quad}l@{}}
\toprule
$j$ & $a_j$ & $j$ & $a_j$ & $j$ & $a_j$ & $j$ & $a_j$\\
\midrule
$0$ & $\phantom{-}1$ & $5$ & $\phantom{-}0.02000542$ & $10$ & $-0.01007476$ & $15$ & $\phantom{-}0.00413216$\\
$1$ & $\phantom{-}0.15211830$ & $6$ & $-0.01334957$ & $11$ & $\phantom{-}0.00896303$ & $16$ & $-0.00403606$\\
$2$ & $-0.08506698$ & $7$ & $\phantom{-}0.00970009$ & $12$ & $-0.00736544$ & $17$ & $\phantom{-}0.00363395$\\
$3$ & $\phantom{-}0.04674648$ & $8$ & $-0.00852986$ & $13$ & $\phantom{-}0.00616254$ & $18$ & $-0.00327830$\\
$4$ & $-0.02962281$ & $9$ & $\phantom{-}0.00863041$ & $14$ & $-0.00513556$ & $19$ & $\phantom{-}0.00335562$\\
\bottomrule
\end{tabular}
\vspace{3pt}
\caption{The coefficients $a_j$ of the function $h$ used for $\Lt$ ($J=20$, $c=\log10^7$).}\label{tab:aj}
\end{table}

\emph{(a) The prime ideals.}  Since $10^7$ is not a prime power, the condition $\Nm\pe^m<e^c=10^7$ in~\eqref{eq:R} selects the same terms as $\Nm\pe^m\le10^7$, and the prime ideals in \cref{prop:criterion} are those of norm at most $10^7$.  We listed them in two ways.  First, with PARI's \texttt{idealprimedec} on the maximal order of $\Lt$, which is certified with \texttt{nfcertify}.  Second, from the decompositions in $\Lo$ and in $\Q(b)$.  The polynomial $x^3+2x-2$ defines $\Q(b)$: if $y$ is a root of it, then $b=(-2y^2+y-4)/5$ is a root of $\psi$.  The discriminant $-140$ of $x^3+2x-2$ equals that of $\Q(b)$, and the index of $\Z[a]$ in the ring of integers of $\Lo$ is $2^7\cdot5\cdot41$ (\cref{lem:fields}).  So for $p\notin\{2,5,7,41\}$ the prime $p$ is unramified in $\Lt=\Lo\otimes_\Q\Q(b)$, and, by the Dedekind--Kummer theorem, its residue degrees in $\Lo$ and in $\Q(b)$ are the degrees of the irreducible factors modulo $p$ of the octic polynomial in~\eqref{eq:L8} and of $x^3+2x-2$.  Each pair of primes of $\Lo$ and of $\Q(b)$ above $p$, of residue degrees $d$ and $d'$, gives $\gcd(d,d')$ primes of $\Lt$ of residue degree $\operatorname{lcm}(d,d')$.  For $p\in\{2,5,7,41\}$ we used \texttt{idealprimedec}.  Both lists consist of the same $665\,770$ prime ideals, above $280\,528$ rational primes, and the sum in~\eqref{eq:R} has $666\,361$ terms.\looseness=-1

\emph{(b) The value of $R$.}  We evaluated~\eqref{eq:R} in ball arithmetic (Arb~\cite{Arb}, through python-flint), in which every real number is represented by an interval that is guaranteed to contain it.  The function $g$ is evaluated by~\eqref{eq:gclosed}.  The integral is split at $\delta=2^{-20}$ and at $c$.  On $[\delta,c]$ it is computed by Arb's certified integration of the analytic integrand.  On $[0,\delta]$ we use $\kappa(x)\le r_1/2+n/x$ and $0\le g(0)-g(x)\le Lx$, where the lower bound is the Cauchy--Schwarz inequality and $L=\sum_j|\beta_j|(1+c\,\omega_j)+\sum_i|S_i|\,\omega_i$ bounds $|g'|$ on $[0,c]$ by~\eqref{eq:gclosed}.  So this part of the integral lies between $0$ and $\delta(nL+r_1L\delta/4)/g(0)$.  On $[c,\infty)$, where $g=0$, the integral equals $r_1(1-\tanh\frac c2)-n\log\tanh\frac c2$.  At $128$-bit precision this gives $R\in[0.629536,\,0.629544]$, the computed interval rounded outward.  At $200$-bit precision and with $\delta=2^{-30}$ it gives $R=0.62954314\pm3.72\cdot10^{-9}$.  The three parts of~\eqref{eq:R} are $r_1+n(\gamma+\log4\pi)-\log|d_K|=-30.84540973\ldots$, $\int_0^\infty(1-\tilde g)\kappa=2.37838643\ldots$ and the prime sum $33.85333930\ldots$, with $g(0)=16.39716346\ldots$.  In particular $R>0$.

\emph{(c) Principality.}  For each of the $665\,770$ prime ideals $\pe$ of (a) we found an element $\alpha\in\Lt$ with $\alpha\mathcal O_{\Lt}=\pe$.  A candidate $\alpha$ was proposed by PARI's \texttt{bnfisprincipal}, from a class group computation that is proved correct only under the generalized Riemann hypothesis.  This computation serves only to find $\alpha$.  Each candidate was then checked by exact arithmetic:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item the coordinates of $\alpha$ on an integral basis of the certified maximal order of $\Lt$ are integers, so $\alpha$ is an algebraic integer;
\item $\lvert\Norm{\Lt/\Q}{\alpha}\rvert=\Nm\pe$;
\item $v_\pe(\alpha)\ge1$.
\end{enumerate}
By (1) and (3), $\alpha\mathcal O_{\Lt}=\pe\mathfrak a$ with $\mathfrak a$ an integral ideal, and by (2), $\Nm\mathfrak a=1$, so $\alpha\mathcal O_{\Lt}=\pe$.  All $665\,770$ prime ideals pass these checks.  The generators are not stored: the program deposited in~\cite{Companion257} finds them again and repeats these exact checks in $3765$ seconds on one core.

\begin{proof}[Proof of \cref{thm:classnumber}]
By (b), $R>0$, so by \cref{prop:criterion} and (a) the classes of the prime ideals of $\Lt$ of norm at most $10^7$ generate the class group of $\Lt$.  By (c) all these classes are trivial.  Hence the class group of $\Lt$ is trivial.
\end{proof}

These computations were repeated by separately written programs (\cref{app:independent}).

\begin{remark}\label{rem:classnumberL8}
As a smaller example of the criterion, with the simplest test function, the same method shows without the generalized Riemann hypothesis that $\Lo$ has class number $1$.  Take $K=\Lo$ ($n=8$, $r_1=2$, $d_K=-2^{14}\cdot5^6\cdot7^7$), $J=1$ and $a_0=1$, so that $h$ is the indicator function of $[-c/2,c/2]$ and $g(x)=\max(c-|x|,0)$, and take $T=e^c=300$.  The sum in~\eqref{eq:R} then runs over the $61$ prime ideals of $\Lo$ of norm less than $300$ ($87$ terms), and $R=1.45103\ldots>0$.  Every prime ideal of $\Lo$ of norm at most $1000$, more than the bound $300$ requires, is principal, as checked in the manner of (c).
\end{remark}

\section{Computations}\label{app:computations}

\subsection{List of computational statements}\label{app:list}

\Cref{tab:computations} lists the statements that rest on, or were checked by, machine computation.  All arithmetic is exact: integers, rationals, polynomials, number fields given by defining polynomials, and finite fields.  The one exception is the enclosure of the number $R$ in \cref{app:classnumber}, which uses ball arithmetic: floating-point intervals that are guaranteed to contain the exact values.  The only class group that the proof uses is that of $\Lt$, determined in \cref{app:classnumber} by an argument that uses no unproved hypothesis.\looseness=-1

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.27\linewidth}>{\raggedright\arraybackslash}p{0.69\linewidth}@{}}
\toprule
Statement & What is computed \\
\midrule
\cref{lem:disc}, \eqref{eq:belyi}, \eqref{eq:bnorms} & polynomial identities, discriminants and resultants \\\addlinespace[2pt]
\cref{lem:fields,lem:labels} & maximal orders of $\Lo$ and $\Lt$ (\texttt{nfinit}, certified by \texttt{nfcertify}), signatures, discriminants, prime decompositions (\texttt{idealprimedec}), labels \\\addlinespace[2pt]
\cref{lem:psi5} & checked by \texttt{factorpadic} (the proof is by hand) \\\addlinespace[2pt]
\cref{prop:A3} & the types of $\Lo$ at the primes $q\equiv1\pmod5$ up to $700$ and the types of the forms of \cref{prop:A1}; the admissible residues, families and the sets $\Iq$ \\\addlinespace[2pt]
\cref{prop:basis}(i), \cref{lem:normdata} & characteristic polynomials and ideal factorizations of the $B_j$; the valuation matrix; the symbol matrices and their ranks; the exact norm identities \\\addlinespace[2pt]
\cref{thm:sieve} & the linear algebra over $\F_5$ and the exhaustive enumeration of the $5^{10}$ vectors of $\mathcal A$ \\\addlinespace[2pt]
\cref{rem:robust,rem:whyfive}, \cref{sec:control} & further runs of the sieve, and the ranks of the maps $c\mapsto\Mq c$ on $\mathcal A$; the tests on the fibres above $\eta=-1$ and $\eta=243$ \\\addlinespace[2pt]
\cref{thm:classnumber} (\cref{app:classnumber}) & the prime ideals of $\Lt$ of norm at most $10^7$ (two methods); an enclosure of $R$ in ball arithmetic; for each of these prime ideals, a generator, checked by exact arithmetic; the corresponding computations for $\Lo$ (\cref{rem:classnumberL8}) \\
\bottomrule
\end{tabular}
\vspace{3pt}
\caption{The computational statements of the paper.}\label{tab:computations}
\end{table}

The computations for \cref{lem:fields,lem:labels,prop:A3,prop:basis,lem:normdata,thm:sieve} take a few minutes in total on one core of a laptop, most of it in the exhaustive sieve.  The tests of \cref{sec:control} take a few minutes each.  The computations of \cref{app:classnumber} take about an hour and a quarter: a few minutes for each list of prime ideals and for the enclosure of $R$, and about an hour for the generators of the $665\,770$ prime ideals.

We describe how the data of \cref{app:data} are obtained and checked.  The field $\Lt$ is built as $\Lo[x]/(x^3+20x^2+350x+8750)$, where the cubic is the minimal polynomial of $25b$, and represented by an absolute defining polynomial of degree $24$.  The elements $a$ and $b$ are expressed in this absolute representation, and the printed elements $B_j$ and $u_i$, given as polynomials in $a$ and $b$, are evaluated there.  The candidates $B_j$ were found with PARI's \texttt{bnfinit} and \texttt{bnfunits}.  This uses the generalized Riemann hypothesis, but only to find the elements, whose properties are then checked unconditionally: the $S$-unit property by characteristic polynomials and by ideal factorization, the valuations by \texttt{nfeltval}, and the independence by the rank of the symbol matrix.  For the auxiliary primes, the residue fields $k(\qq)$ and $k(\qQ)$ are handled with \texttt{nfmodpr}.  The roots of $f_{\bar\eta}$ in $k(\qq)$ are found with \texttt{polrootsmod} and transported to $k(\qQ)$ by lifting to $\Lo$, embedding in $\Lt$ and reducing.  A separate program recomputes every row of every matrix $\Mq$ from the description of the primes in \cref{tab:primesq} alone, by arithmetic in finite fields (\texttt{ffgen}, \texttt{ffextend}), and finds the same $97$ rows.

\subsection{Independent second computations}\label{app:independent}

The following computations were repeated by separately written programs, which share with the first ones only the definitions in the text and, where stated, the printed data and the defining polynomial of $\Lt$.
\begin{itemize}[leftmargin=2em]
\item \emph{The auxiliary primes and the sets $\Iq$} (\cref{prop:A3}), in Python with FLINT and explicitly constructed finite fields: the same set $\cQ$, the same entries of \cref{tab:aux} and the same sets $\Iq$.  This program also checked that every vector of every $\Iq$ satisfies the relation between the symbols above a prime $\qq$ of $\Lo$ and the symbol of $2$ at $\qq$ that \cref{prop:D2} implies.
\item \emph{The sieve} (\cref{thm:sieve}) \emph{and the tests of \cref{sec:control}}, with an independent model of $\Lt$, its own basis of $S$-units, the norm condition imposed through valuations and residue symbols in $\Lo$, and its own labels and sets $\Iq$: the same dimensions $14$ and $10$, the same counts $36\,875$, $567$, $19$, $1$, $0$, and the same single survivor in both test fields.  It also agrees with the printed valuation matrix, norm identities, matrices $\Mq$ and sets $\Iq$.\looseness=-1
\item \emph{The class number of $\Lt$} (\cref{app:classnumber}).  Two programs, both starting from the same defining polynomial of $\Lt$ as the first ones, list the prime ideals of norm at most $10^7$, by the Dedekind--Kummer theorem for the primes not dividing its index and, for the few others, by \texttt{idealprimedec} or a second defining polynomial, and find the same $665\,770$ prime ideals.  Each encloses $R$ with its own closed form for $g$ and its own treatment of the integral, and both obtain $R=0.62954313841571501\ldots$, with radii less than $2.5\cdot10^{-21}$ and $3.3\cdot10^{-19}$.  A further program proves again that all $665\,770$ prime ideals are principal, with another defining polynomial of $\Lt$ and its own certified maximal order.
\end{itemize}

\subsection{Software}\label{app:software}

The computations used PARI/GP 2.17.3~\cite{PARI}, Python 3.12 with NumPy, SciPy, SymPy and mpmath, and FLINT 3.3~\cite{FLINT} through python-flint 0.8, including the ball arithmetic of Arb~\cite{Arb} for \cref{app:classnumber}.

\subsection{Data availability}\label{app:data-availability}

The inputs, programs and outputs of all computations, with scripts that run them in order and a document that describes them, are deposited at~\cite{Companion257}.  The Lean formalization of \cref{thm:L8,thm:main} described in \cref{sec:assumed} is deposited at~\cite{Lean257}.

\section*{Declarations}

\subsection*{Research methodology}
The author designed and operated the multi-agent research system used in this work, built on Anthropic Claude Opus~5.5.  The system carried out literature analysis, mathematical development and computation, with checks assigned to agents separate from those developing the arguments.

\subsection*{Funding}
This research did not receive any specific grant from funding agencies in the public, commercial, or not-for-profit sectors.

\subsection*{Declaration of competing interests}
The author declares no competing financial interests or personal relationships that could have appeared to influence the work reported in this paper.

\subsection*{Declaration of generative AI and AI-assisted technologies in the manuscript preparation process}
Anthropic Claude Opus~5.5 was used to draft and revise the manuscript.  The author reviewed the material and takes full responsibility for the article.

\enlargethispage{4\baselineskip}
\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}